\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={H\"ormander's minimum principle characterizes P-convexity for singular supports},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cS}{\mathcal S}
\newcommand{\cP}{\mathcal P}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\ssupp}{sing\,supp}
\DeclareMathOperator{\WF}{WF}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}

\title{H\"ormander's minimum principle characterizes\\ \(P\)-convexity for singular supports}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 29 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let \(P(D)\ne0\) be a differential operator with constant coefficients in \(\RR^n\). H\"ormander found a condition on the behaviour of \(P\) at infinity under which a vector space \(V\subseteq\RR^n\) is the singular support of a solution of \(P(D)u=0\). We call these spaces the carriers of \(P\) and prove that they give the smallest possible singular supports: if \(P(D)u\) is smooth in the open set \(X\), but \(u\) is not, then the singular support of \(u\) contains a connected component of \((x+V)\cap X\) for some \(x\in X\) and some carrier \(V\). It follows that \(X\) is \(P\)-convex for singular supports if and only if the distance to the complement of \(X\) satisfies the minimum principle in all affine spaces that are parallel to a carrier. H\"ormander had proved that this is necessary. Together with \(P\)-convexity for supports it describes the open sets in which the equation \(P(D)u=f\) has a distribution solution \(u\) for every distribution \(f\). We use these results for two other questions. Bonet and Doma\'nski asked whether \(P(D)\) maps \(\cD'(X\times\RR)\) onto itself if it maps \(\cD'(X)\) onto itself, that is, whether solutions can be chosen that depend on a parameter in the same way as the right side. Kalmes showed that the answer is no in general. We describe the sets \(X\) for which \(P(D)\) maps \(\cD'(X\times\RR)\) onto itself. The answer is yes for all operators that are as strong as their principal part, for example for homogeneous and for hyperbolic operators, and we also find it for all operators whose principal part does not vanish identically on any two-dimensional vector space. On the way we get a necessary condition for \(P\)-convexity for supports, which contains H\"ormander's condition on the characteristic hyperplanes and a condition of Cia\'s and Kalmes. The second question is when through every singular point of every solution there is a curve of singular points whose directions belong to a given closed convex cone that contains no line. This is so if and only if no hyperplane with a normal in the interior of the dual cone is a carrier. The theorems on singular supports are also true for each direction of the wave front set separately.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{Carriers of singularities}

Let \(P\ne0\) be a polynomial in \(n\) variables with complex coefficients and \(P(D)\) the differential operator with \(D=-i\partial\). For a vector space \(W\subseteq\RR^n\), \(\xi\in\RR^n\) and \(t>0\) let
\[
\tilde P_W(\xi,t)=\max\{|P(\xi+w)|:w\in W,\ |w|\le t\},\qquad\tilde P(\xi,t)=\tilde P_{\RR^n}(\xi,t) .
\]
H\"ormander \cite{Hor72}, \cite[(11.3.2)]{HorII} defined
\begin{equation}\label{e:sigma}
\sigma_P(W)=\inf_{t>1}\ \liminf_{\xi\to\infty}\ \frac{\tilde P_W(\xi,t)}{\tilde P(\xi,t)}
\end{equation}
and proved the following theorem \cite[Theorem~11.3.1]{HorII}: \emph{if \(V\) is a vector space with \(\sigma_P(V^\perp)=0\), then for every \(k\ge0\) there is a function \(u\in C^k(\RR^n)\) with \(P(D)u=0\) whose singular support is \(V\), and \(u\) is not of class \(C^{k+1}\) near any point of \(V\).} For example, if the principal part \(P_m\) is real, with the gradient \(P_m'\), and \(P_m'(\theta)\ne0\) at its real zeros \(\theta\ne0\), then these are the vector spaces that contain a bicharacteristic line \(\RR P_m'(\theta)\).

\begin{definition}\label{def:carrier}
Let \(\theta\) be a unit vector. A vector space \(V\subseteq\RR^n\) is a \emph{carrier of \(P\) in the direction \(\theta\)} if for every \(\delta>0\)
\begin{equation}\label{e:carrier}
\inf_{t>1}\ \liminf_{\xi\to\infty,\ |\xi/|\xi|-\theta|<\delta}\ \frac{\tilde P_{V^\perp}(\xi,t)}{\tilde P(\xi,t)}=0 .
\end{equation}
It is a \emph{carrier of \(P\)} if this is so for some \(\theta\).
\end{definition}

Since the unit sphere is compact, \(V\) is a carrier of \(P\) if and only if \(\sigma_P(V^\perp)=0\). The space \(\{0\}\) is never a carrier, and a vector space that contains a carrier is a carrier. The word is taken from \cite[p.~78]{HorII}, where the carriers that contain no smaller carrier are called minimal carriers of singularities. Yamada \cite{Yam75} studied them. A paper of Persson \cite{Per72} on extreme singular supports is known to us only by its title.

For \(u\in\cD'(X)\) and a unit vector \(\theta\) let \(\WF_\theta(u)\) be the set of all \(x\in X\) with \((x,\theta)\in\WF(u)\). This is a closed subset of \(X\), and the singular support of \(u\) is the union of these sets for all \(\theta\). Our main theorem says that singularities cannot be confined to sets that are smaller than the carriers.

\begin{theorem}\label{thm:smallest}
Let \(X\subseteq\RR^n\) be open, let \(\theta\) be a unit vector and \(u\in\cD'(X)\) with \(\WF_\theta(P(D)u)=\varnothing\). If \(\WF_\theta(u)\) is not empty, then it contains a connected component of \((x+V)\cap X\) for some \(x\in X\) and some carrier \(V\) of \(P\) in the direction~\(\theta\).
\end{theorem}

In particular, if \(P(D)u\) is smooth and \(u\) is not, then \(\ssupp u\) contains a connected component \(Y\) of \((x+V)\cap X\) for some carrier \(V\). This is the best possible statement of this kind. For let \(V\) be any carrier, and let \(Y\) be a component of \((x+V)\cap X\). The set \(Y\) and the union of the other components are closed in \(X\). So there is a \(\chi\in C^\infty(X)\) that is \(1\) near \(Y\) and \(0\) near the other components. If \(v\) is H\"ormander's solution, translated by \(x\), then \(u=\chi v\) has the singular support \(Y\), and \(P(D)u\) is smooth. For \(X=\RR^n\) we see that the minimal elements among the non-empty singular supports of solutions of \(P(D)u=0\) are the affine spaces \(x+V\) for the carriers \(V\) that contain no smaller carrier.

Shirota \cite{Shi62} found a necessary and sufficient condition on the complex zeros of \(P\) for the continuation of the smoothness of solutions across a hyperplane. H\"ormander proved theorems on the continuation of smoothness for vector spaces of all dimensions, see \cite[Theorem~5.2]{Hor70}, \cite{Hor72,Hor72S} and \cite[Theorem~11.3.6 to Theorem~11.3.13]{HorII}. For analytic singularities and for systems see Andersson \cite{And71} and Liess \cite{Lie83,Lie88}. For example, a solution whose singular support is contained in a vector space \(V\) is smooth, or its singular support is \(V\), if \(V\) is a carrier that contains no smaller carrier. If all localizations of \(P\) at infinity (see Section~\ref{sec:examples}) have degree at most \(1\), as for operators of principal type, then H\"ormander proved more than Theorem~\ref{thm:smallest} says: if \(P(D)u\) is smooth and \(x\in\WF_\theta(u)\), then there is a carrier \(V\) in the direction \(\theta\) such that the component of \((x+V)\cap X\) that contains \(x\) is a subset of \(\WF_\theta(u)\) \cite[Theorems~1.5.1 and 1.6.5]{Hor71}. In \cite{Hor72} there is such a theorem for singular supports under a uniform condition on the localizations, see \cite[Theorem~3.6]{Yam75}. But in general singularities need not spread along a vector space through every singular point \cite[p.~249]{Yam75}, \cite[p.~79]{HorII}. For \(P(D)=D_2D_3\) in \(\RR^3\) and
\begin{equation}\label{e:hormanderexample}
u=\delta(x_1)\bigl(g(x_2)-h(x_3)\bigr)
\end{equation}
with the characteristic functions \(g\) and \(h\) of \((-1,1)\) and \((2,3)\) we have \(P(D)u=0\) and \(0\in\ssupp u\), but no straight line through \(0\) is contained in \(\ssupp u\) \cite[p.~79]{HorII}. Theorem~\ref{thm:smallest} says what remains true. The singular support contains a component of an affine space, but there need not be one through every singular point. For \eqref{e:hormanderexample} these are the lines \(x_1=0\), \(x_2=\pm1\) and the lines \(x_1=0\), \(x_3=2\) or \(3\). But \(X\) can be any open set. So every open neighbourhood \(U\subseteq X\) of a singular point contains a component of \((x+V)\cap U\) that belongs to the singular support, for some \(x\in U\) and some carrier \(V\).

\subsection{The equation \texorpdfstring{\(P(D)u=f\)}{P(D)u=f} in spaces of distributions}

Malgrange \cite[Chap.~I, Th\'eor\`eme~4]{Mal56} proved that \(P(D)C^\infty(X)=C^\infty(X)\) if and only if \(X\) is \emph{\(P\)-convex for supports}: for every compact set \(K\subset X\) there is a compact set \(K'\subset X\) such that \(\supp\mu\subseteq K'\) for all \(\mu\in\cE'(X)\) with \(\supp P(-D)\mu\subseteq K\) (it is enough to require this for \(\mu\in C_c^\infty(X)\), see \cite[Definition~10.6.1 and Theorem~10.6.3]{HorII}). H\"ormander \cite{Hor62} proved that \(P(D)\cD'(X)=\cD'(X)\) if and only if \(X\) has this property and the same property with singular supports in place of supports. An open set with the second property is called \emph{\(P\)-convex for singular supports} \cite[Definition~10.7.1]{HorII}. This is so if and only if for every \(f\in\cD'(X)\) there is a \(u\in\cD'(X)\) with \(P(D)u-f\in C^\infty(X)\) \cite[Theorems~10.7.6 and 10.7.8]{HorII}.

Which open sets have these properties? Let \(d_X(x)\) be the distance from \(x\) to \(\RR^n\setminus X\), and \(d_X=\infty\) for \(X=\RR^n\). We say that a function \(d\) on \(X\) \emph{satisfies the minimum principle} in an affine space \(A\) if \(\min_Kd=\min_{\partial K}d\) for all compact sets \(K\ne\varnothing\) in \(X\cap A\), where \(\partial K\) is the boundary of \(K\) in \(A\). H\"ormander proved that \(d_X\) satisfies the minimum principle in all affine spaces that are parallel to a carrier if \(X\) is \(P\)-convex for singular supports \cite[Corollary~11.3.2]{HorII}. H\"ormander wrote in 1983 that no complete geometric characterization of \(P\)-convexity for (singular) supports was known \cite[p.~50]{HorII}. For supports the problem is still far from being solved, see \cite[Section~3]{CiKa26}. For singular supports we have the following answer.

\begin{theorem}\label{thm:convex}
Let \(X\subseteq\RR^n\) be open and \(P\ne0\). The following statements are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(X\) is \(P\)-convex for singular supports.
\item \(d_X\) satisfies the minimum principle in \(x+V\) for all \(x\in\RR^n\) and all carriers \(V\) of \(P\).
\end{enumerate}
Therefore the equation \(P(D)u=f\) has a solution \(u\in\cD'(X)\) for every \(f\in\cD'(X)\) if and only if \(X\) is \(P\)-convex for supports and \textup{(b)} is true.
\end{theorem}

It was known in the following cases that (b) implies (a). H\"ormander proved it if each localization of \(P\) at infinity depends on one real variable only \cite[Theorem~7.2]{Hor70}. This is always so for \(n=2\) \cite[Corollary~7.3]{Hor70}; for the plane Kalmes found another proof \cite[Theorem~11]{Kal11}. H\"ormander also proved it if all localizations have degree at most \(1\) \cite[Theorem~1.4.6]{Hor71}, and he showed for every \(P\) that \(X\) is \(P\)-convex for singular supports if the sets \(X\cap(x+V_Q^\perp)\) are convex for all \(x\) and all localizations \(Q\), where \(V_Q\) is the space of all \(\eta\) with \(Q(\,\cdot\,+t\eta)=Q\) for all \(t\in\RR\) \cite[Theorem~7.1]{Hor70}. Kalmes proved it for every \(P\) if \(X\) is the complement of a closed convex cone that contains no line \cite[Theorem~13]{Kal12b}, and in the case that there is a carrier \(W\) that is contained in all hyperplanes that are carriers \cite[Theorem~1 and Corollary~6]{Kal19}; here (b) means that \(d_X\) satisfies the minimum principle in all \(x+W\). There is also a sufficient condition with exterior cones \cite[Theorem~9]{Kal11}. H\"ormander thought it possible that \(X\) is \(P\)-convex for singular supports if and only if it is \(Q\)-convex for supports for all localizations \(Q\) of \(P\) at infinity, above all if every \(Q\) is elliptic as an operator in \(V_Q^\perp\) \cite[p.~112]{Hor71}. An example of Kalmes \cite{Kal12} shows that this is not true for all \(P\), and Example~\ref{ex:scales} shows that it is not true either if all \(Q\) are elliptic in this sense. In the example of Kalmes \(P(D)\) is hypoelliptic in \(\RR^n\) and \(X\subset\RR^n\) is \(P\)-convex for supports, but \(X\times\RR\) is not convex for singular supports with respect to \(P(D)\) as an operator in \(\RR^{n+1}\). All localizations of this operator are constants or multiples of polynomials \(P(\eta+\,\cdot\,)\), and with respect to these \(X\times\RR\) is convex for supports. The same example answers another question of H\"ormander. If \(P\)-convexity for supports implies \(P\)-convexity for singular supports for all open sets, then the real characteristics of all localizations of \(P\) at infinity are characteristics of \(P\), and he did not know whether the converse is true \cite[remark after Corollary~7.3]{Hor70}. It is not. For the localizations \(P(\eta+\,\cdot\,)\) have the same real characteristics as \(P(D)\) as an operator in \(\RR^{n+1}\), and \(X\times\RR\) is convex for supports with respect to this operator, but not for singular supports.

In \cite[Corollary~6]{Kal19} it is supposed that the hyperplanes that are carriers are exactly those that contain \(W\), and also that \(W\) itself is a carrier. Kalmes did not know whether the second condition is redundant \cite[Remark~7]{Kal19}. In Section~\ref{sec:examples} we show that it is redundant if the codimension of \(W\) is at most \(2\), but not for larger codimensions (Propositions~\ref{prop:question} and~\ref{prop:codimension}).

\subsection{Solutions that depend on a parameter}

Suppose that the right side of the equation \(P(D)u=f\) depends on a parameter. Can we choose solutions that depend on it in the same way? For smooth functions this is always possible: if \(P(D)\) maps \(C^\infty(X)\) onto itself, then it also maps \(C^\infty(X\times\RR)\) onto itself, where it acts in the variables of \(X\) \cite[Corollary~2]{FrKa10}. For distributions Bonet and Doma\'nski \cite[Problem~9.1]{BoDo06} asked:
\begin{equation}\label{e:question}
\text{does }P(D)\text{ map }\cD'(X\times\RR)\text{ onto itself if it maps }\cD'(X)\text{ onto itself?}
\end{equation}
They proved that for given \(P\) and \(X\) with \(P(D)\cD'(X)=\cD'(X)\) the answer is yes if and only if the space of all \(u\in\cD'(X)\) with \(P(D)u=0\) has the property \((P\Omega)\), an invariant from the theory of locally convex spaces \cite[Proposition~8.3]{BoDo06}. The answer is yes if \(X\) is convex, because then \(X\times\RR\) is also convex \cite[Theorems~10.6.2 and~10.7.2]{HorII}. For all \(X\) it is yes for elliptic operators \cite[Proposition~2.5 and Theorem~2.6]{Vog83}, \cite[Corollary~14]{FrKa10}, for \(n=2\) \cite[Theorem~21]{Kal12b}, for operators that act only in the directions of a subspace and are elliptic there and for products of operators of order one \cite[Theorem~16]{Kal19}, and for semielliptic operators \cite[Theorem~22]{CiKa26}. But for every \(n\ge3\) there are a hypoelliptic operator \(P(D)\) and an open set \(X\) for which it is no \cite{Kal12}.

The number \(\sigma_P(W)\) describes the polynomial \(P\) at infinity. With a parameter we have to consider all points of \(\RR^n\). Let
\begin{equation}\label{e:numbers}
\sigma_P^0(W)=\inf_{t>1}\ \inf_{\xi\in\RR^n}\ \frac{\tilde P_W(\xi,t)}{\tilde P(\xi,t)} .
\end{equation}
This number was also introduced by H\"ormander \cite{Hor72}, see \cite[Lemmas~4 and~5]{Kal12b}. We have \(\sigma_P^0(W)\le\sigma_P(W)\).

\begin{theorem}\label{thm:parameter}
Let \(X\subseteq\RR^n\) be open and \(P\ne0\). The following statements are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(P(D)\) maps \(\cD'(X\times\RR)\) onto itself.
\item \(P(D)\) maps \(\cD'(X\times Y)\) onto itself for all open sets \(Y\subseteq\RR^k\), \(k\ge1\).
\item \(d_X\) satisfies the minimum principle in \(x+V\) for all \(x\in\RR^n\) and all vector spaces \(V\subseteq\RR^n\) with \(\sigma_P^0(V^\perp)=0\).
\end{enumerate}
\end{theorem}

That (a) implies (c) follows from H\"ormander's necessary condition and a lemma of Frerick and Kalmes (Lemma~\ref{lem:augmented}). Kalmes proved the converse for \(n=2\) \cite[Theorems~19 and~21]{Kal12b}, for complements of closed convex cones that contain no line \cite[Theorem~13]{Kal12b} and for semielliptic operators \cite[Theorem~15]{Kal19}. With a partition of unity one can take any manifold \(Y\) in (b). For the circle this is a statement on sequences: if \(f_k\in\cD'(X)\), \(k\in\ZZ\), grows over every compact subset of \(X\) at most like a power of \(|k|\), then the equations \(P(D)u_k=f_k\) have solutions \(u_k\) with this property; compare \cite[Section~1]{Kal12}. If \(P(D)\) maps \(\cD'(X)\) onto itself, then (c) is a geometric description of the property \((P\Omega)\) for the space of all \(u\in\cD'(X)\) with \(P(D)u=0\), and also of Vogt's property \((\Omega)\) for the space of all \(u\in C^\infty(X)\) with \(P(D)u=0\) \cite[Theorem~4.1]{DeKa23}. Debrouwere and Kalmes described these properties by means of fundamental solutions \cite[Theorem~1.1]{DeKa25} and asked for concrete necessary and sufficient conditions on \(X\) and \(P\).

For the question \eqref{e:question} we have to compare \(\sigma_P\) and \(\sigma_P^0\). Let \(m\) be the degree and \(P_m\) the principal part of \(P\). We say that \(P\) is \emph{degenerate} on a vector space \(W\ne\{0\}\) if for every \(N\in W\setminus\{0\}\) there are an \(e\in W^\perp\) and a number \(\mu\ge1\) such that, with \(\partial_e=\sum e_j\partial/\partial\xi_j\),
\begin{equation}\label{e:degenerate}
\partial_e^jP_m=0\ \text{ on }W\text{ for }0\le j<\mu,\qquad\partial_e^\mu P_m(N)\ne0 .
\end{equation}
So \(P_m=0\) on \(W\), and the order to which \(P_m\) vanishes in the direction \(e\) is the same at all points of \(W\) near \(N\). For \(\mu=m\) this notion is due to Cia\'s and Kalmes \cite[Definition~6]{CiKa26}. If \(P_m(N)=0\), then \(P\) is degenerate on the line \(\RR N\), because there is an \(e\in N^\perp\) for which the polynomial \(P_m(N+\eta e)\) in \(\eta\) is not identically \(0\). The operators \(P\) and \(P_m\) are called \emph{equally strong} if \(C^{-1}\tilde P_m(\xi,1)\le\tilde P(\xi,1)\le C\tilde P_m(\xi,1)\) for all \(\xi\in\RR^n\) with some \(C>0\). This is so if \(P\) is homogeneous, if \(P\) is hyperbolic in the sense of G\aa rding \cite[Theorems 12.4.2 and~12.4.6]{HorII}, and also if \(P\) is of principal type, that is, if \(P_m'(\xi)\ne0\) for all \(\xi\in\RR^n\setminus\{0\}\) \cite[Theorem~10.4.10]{HorII}.

\begin{theorem}\label{thm:question}
Let \(P\ne0\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(P\) and \(P_m\) are equally strong, then the answer to \eqref{e:question} is yes for all open sets \(X\subseteq\RR^n\). In this case \(P(D)\) maps \(\cD'(X)\) onto itself if and only if \(X\) is \(P\)-convex for singular supports.
\item Suppose that every vector space \(W\ne\{0\}\) with \(\sigma_P^0(W)=0\) and \(\sigma_P(W)\ne0\) is contained in a vector space on which \(P\) is degenerate. Then the answer to \eqref{e:question} is yes for all open sets \(X\subseteq\RR^n\).
\item Suppose that there is a vector space \(W\) with \(\sigma_P^0(W)=0\) and \(\sigma_P(W)\ne0\) that contains a vector \(N\) with \(P_m(N)\ne0\). Then there is a bounded open set \(X\subset\RR^n\) for which the answer to \eqref{e:question} is no.
\end{enumerate}
\end{theorem}

Kalmes proved the first statement in (a) for products of operators of order one \cite[Theorem~16]{Kal19}, and for all operators that are as strong as their principal part if \(X\) has a special form \cite[Corollary~16]{Kal12b}, \cite[Theorem~3.16]{KalH}. For operators of principal type with real \(P_m\) the second statement in (a) is a theorem of H\"ormander \cite[Theorem~10.8.9 and Corollary~10.8.10]{HorII}. The heat operator shows that it is not true for all \(P\). If \(P\) is hyperbolic, then the carriers that contain no smaller carrier are lines \cite[Theorem~4.4]{Yam75}. So in this case \(P(D)\) maps \(\cD'(X)\) onto itself if and only if \(d_X\) satisfies the minimum principle in \(x+V\) for all \(x\) and all lines \(V\) that are carriers. If \(P\) is also of principal type and \(P_m\) is real, then these are the lines \(\RR P_m'(\theta)\) with \(P_m(\theta)=0\), \(\theta\ne0\). Part (b) contains the theorem of Cia\'s and Kalmes on semielliptic operators, because for these the real zeros of \(P_m\) form a vector space on which \(P\) is degenerate with \(\mu=m\) \cite[Proposition~6]{FrKa10}, and \(\sigma_P^0(W)=0\) if and only if \(P_m=0\) on \(W\) \cite[Theorem~8]{FrKa10}. It can also be used for operators that are not semielliptic (Example~\ref{ex:flat}(a)). If \(W\) in (c) contains a vector \(N\) with \(P_m(N)\ne0\) and \(\sigma_P(\RR N)\ne0\), for example if \(P(D)\) is hypoelliptic, then (c) follows from a theorem of Kalmes on the complements of cones \cite[Theorem~13]{Kal12b}, and in this way he found the first examples \cite{Kal12}. If the set of all real zeros of \(P_m\) contains no two-dimensional vector space, then (b) or (c) can be used, and the question is answered. It remains open if \(P_m=0\) on all vector spaces \(W\) with \(\sigma_P^0(W)=0\) and \(\sigma_P(W)\ne0\), but the hypothesis of (b) is not satisfied. Then the answer can be no (Example~\ref{ex:flat}).

The proof of (b) uses a necessary condition for \(P\)-convexity for supports: \emph{if \(P\) is degenerate on \(W\) and \(P(D)\) maps \(C^\infty(X)\) onto itself, then \(d_X\) satisfies the minimum principle in all \(x+W^\perp\)} (Theorem~\ref{thm:degenerate}). For \(\dim W=1\) it is a theorem of H\"ormander \cite[Theorem~10.8.1]{HorII}, and for \(\mu=m\) it was proved by Cia\'s and Kalmes \cite[Theorem~14]{CiKa26}. In Section~\ref{sec:principal} we also show that \(P_m(D)\) maps \(\cD'(X\times\RR)\) onto itself if \(P(D)\) does.

\subsection{Curves of singular points}\label{ssec:curves}

If the principal part of \(P\) is real and has a simple zero at \(\theta\), then the singularities with the frequency \(\theta\) of a solution of \(P(D)u=0\) lie on bicharacteristic lines. In general there are singular points through which no line of singular points goes, as \eqref{e:hormanderexample} shows. But often there are curves. Let \(\Gamma\subset\RR^n\) be an open convex cone that is not empty and does not contain \(0\), and let \(\Gamma^\circ\) be the set of all \(x\in\RR^n\) with \(\langle x,\nu\rangle\ge0\) for all \(\nu\in\Gamma\). We choose a vector \(N\in\Gamma\). Since it is an interior point of \(\Gamma\), there is a number \(\kappa>0\) with
\begin{equation}\label{e:dualcone}
\langle x,N\rangle\ge\kappa|x|\qquad(x\in\Gamma^\circ) .
\end{equation}
A function \(x:I\to\RR^n\) on an interval \(I\) is called a \emph{\(\Gamma^\circ\)-curve} if
\begin{equation}\label{e:conecurve}
x(t)-x(s)\in\Gamma^\circ\quad\text{and}\quad\langle x(t)-x(s),N\rangle=t-s\qquad(s,t\in I,\ s<t) .
\end{equation}
Then \(|x(t)-x(s)|\le\kappa^{-1}|t-s|\). So \(x\) is Lipschitz continuous, and \(x'(t)\in\Gamma^\circ\) for almost all \(t\). The vector \(N\) determines only the parameter \(t\). For example, if \(\Gamma\) is the cone \(\tau>|\eta|\) in \(\RR\times\RR^{n-1}\), then the \(\Gamma^\circ\)-curves describe the motions with a speed of at most \(1\).

\begin{definition}\label{def:continues}
Let \(X\subseteq\RR^n\) be open, and let \(F\) and \(G\) be closed subsets of \(X\). We say that \(F\) \emph{continues along \(\Gamma^\circ\) up to \(G\)} if for every \(x_0\in F\setminus G\) there are \(-\infty\le a<0<b\le\infty\) and a \(\Gamma^\circ\)-curve \(x:(a,b)\to F\setminus G\) with \(x(0)=x_0\) such that \(x(t)\) converges for \(t\to a\) to a point of \(G\cup\partial X\) if \(a\) is finite, and for \(t\to b\) if \(b\) is finite.
\end{definition}

\begin{theorem}\label{thm:curves}
Let \(P\ne0\) be a polynomial and \(\theta\) a unit vector. The following statements are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For no \(\nu\in\Gamma\) is the hyperplane \(\nu^\perp\) a carrier of \(P\) in the direction \(\theta\).
\item For all open sets \(X\subseteq\RR^n\) and all \(u\in\cD'(X)\) the set \(\WF_\theta(u)\) continues along \(\Gamma^\circ\) up to \(\WF_\theta(P(D)u)\).
\end{enumerate}
The same is true without a direction: for no \(\nu\in\Gamma\) is \(\nu^\perp\) a carrier of \(P\) in any direction if and only if for all \(X\) and \(u\) as in \textup{(b)} the set \(\ssupp u\) continues along \(\Gamma^\circ\) up to \(\ssupp P(D)u\).
\end{theorem}

Theorem~\ref{thm:smallest} gives larger subsets of \(\WF_\theta(u)\), pieces of affine spaces, but not through every point. Here we get only curves, but through every point. The set of all \(\nu\ne0\) for which \(\nu^\perp\) is not a carrier in the direction \(\theta\) is open. So if one hyperplane \(N^\perp\) is not a carrier in this direction, then (a) is true for a small cone \(\Gamma\) with \(N\in\Gamma\). If (a) is true, if \(\WF_\theta(P(D)u)\) is empty and if \(\WF_\theta(u)\) is contained in a closed subset of \(X\) that contains no curve as in Definition~\ref{def:continues} with \(G=\varnothing\), then \(\WF_\theta(u)\) is empty.

For hyperbolic operators such curves are known. In this case one can take for \(\Gamma^\circ\) the local propagation cone of Atiyah, Bott and G\aa rding \cite{ABG70}, which depends only on the principal part (Theorem~\ref{thm:hyperbolic}). Kajitani and Wakabayashi proved for wave front sets in certain Gevrey classes and for all microhyperbolic operators, also with variable coefficients, that through every point of the wave front set of a solution goes a curve of this kind \cite[Theorem~1.4]{KaWa89}, and then for \(\WF(u)\) under the condition that certain microlocal estimates are satisfied \cite[Theorem~1.3]{KaWa91}, see \cite[Proposition~3.1]{Wak14}. By \cite[p.~4]{KaWa94b} this applies to the hyperbolic operators with constant coefficients. For these operators results of this kind were essentially obtained already in \cite{Wak83}. These curves are the generalized flows of Wakabayashi \cite{Wak85}; Leray and R.~Lascar had defined similar flows, see \cite[p.~172]{KaWa89}. For singular supports and all operators there is a theorem of H\"ormander: if \(F\) is a closed cone that contains a half-space of \(V_Q^\perp\) for every localization \(Q\) of \(P\) at infinity, with \(V_Q\) as after Theorem~\ref{thm:convex}, if \(P(D)u\) is smooth and \(x\in\ssupp u\), then the component of \(\ssupp u\cap(x+F)\) that contains \(x\) is not compact \cite[Theorem~5.2]{Hor70}. Apart from this we know no source for the curves if \(P\) is not hyperbolic near the direction \(\theta\), and none for the necessity of the condition in Theorem~\ref{thm:curves}.

\subsection{The ideas of the proofs}

For Theorem~\ref{thm:smallest} we test \(u\) with the functions \(e^{-i\langle x,\xi\rangle-\frac t2|x-y|^2}\), where \(t\) is larger than all multiples of \(\log|\xi|\) and smaller than all powers of \(|\xi|\). Then powers of \(|\xi|\) are not important, and \emph{small} means \(O(e^{-ct})\) with some \(c>0\). Up to a simple factor the result is a holomorphic function of \(y-i\xi/t\), and the logarithm of its absolute value is subharmonic. We can also replace \(t\) by \(\eps t\) with \(\eps\to0\). After this change the part of \(u\) that was small is negligible, and the set of the singularities plays the role of a support. At the boundary points of a support one finds all frequencies in the direction of the normal, as in Holmgren's theorem and its microlocal form. In our case this gives singularities of \(u\) at frequencies \(\xi+\eps t\nu\) with the normal \(\nu\). On this scale the operator is described by a limit \(q\) of the polynomials \(P(\xi+t\zeta)/\tilde P(\xi,t)\). If \(\nu\) is not orthogonal to the space \(V\) of the variables on which \(q\) depends, then the limit at the new frequencies depends on fewer variables. So if we choose the limit such that \(V\) is as small as possible, then the set of the singularities has no boundary points in the spaces \(x+V\).

Theorem~\ref{thm:convex} follows from Theorem~\ref{thm:smallest} by an argument with the minimum of \(d_X\) on the set of the singularities, as in H\"ormander's proof for operators of real principal type \cite[Theorem~10.8.9]{HorII}. The methods are those of the theory of analytic singularities, with \(1/t\) as a small parameter. The transform in Section~\ref{sec:gauss} is the one of Bros and Iagolnitzer, see \cite[(9.6.1)]{HorI}. Lemma~\ref{lem:scale}(b), our main tool, corresponds to a theorem of Kashiwara, which extends the theorem on the normals of the support \cite[Theorem~8.5.6]{HorI}: at a point of the support with the exterior normal \(\nu\) the analytic wave front set contains with \(\xi\) also all \(\xi+r\nu\), \(r\in\RR\) \cite[Theorem~9.6.6 and Corollary~9.6.8]{HorI}. Sj\"ostrand proved it with subharmonic functions, see \cite[p.~369]{HorI}, and our proof is of the same kind.

For Theorem~\ref{thm:parameter} we regard \(P\) as a polynomial on \(\RR^n\times\RR\) that does not depend on the last variable. For fixed \(\xi\) and \(\tau\to\infty\) the points \((\xi,\tau)\) tend to infinity, but the polynomial near them is always \(P(\xi+\,\cdot\,)\). Therefore the behaviour of \(P\) at all points of \(\RR^n\) is important for the singularities on \(X\times\RR\), and not only the behaviour at infinity. For singular supports this is in the work of H\"ormander and Yamada, see \cite[Proposition~2.2(i) and p.~251~f.]{Yam75}, and Frerick and Kalmes used it for the question \eqref{e:question} \cite[Lemma~4]{FrKa10}. Theorem~\ref{thm:convex} makes it possible to use this for all \(P\) and \(X\). If \(P\) and \(P_m\) are equally strong, then a change of the scale carries every point \(\xi\) to infinity, and we get nothing new. For Theorem~\ref{thm:question}(c) we take the points under a saddle. For (b) we construct solutions of \(P(-D)u=0\) whose supports are bounded by a paraboloid in some of the variables (Section~\ref{sec:supports}).

The proof of Theorem~\ref{thm:curves} has two parts. The first one is a lemma on closed sets \(F\) (Lemma~\ref{lem:curves}): \(F\) continues along \(\Gamma^\circ\) up to \(G\) if and only if \(F\) has no exterior normal in \(\Gamma\cup(-\Gamma)\) at the points outside of \(G\). The second part says what the normals of \(\WF_\theta(u)\) can be. If \(\nu\) is a normal, then \(\nu^\perp\) is a carrier. For \(\ssupp u\) this is H\"ormander's analogue of Holmgren's theorem \cite[Theorem~11.3.6]{HorII}. For each direction \(\theta\) separately we derive it from Theorem~\ref{thm:smallest}. The idea to study supports with the normals of closed sets is due to Bony \cite{Bon69} and H\"ormander.

Theorem~\ref{thm:smallest} is proved in Section~\ref{sec:smallest}, Theorem~\ref{thm:convex} in Section~\ref{sec:minimum}, Theorem~\ref{thm:parameter} in Section~\ref{sec:parameter}, Theorem~\ref{thm:question} in Sections~\ref{sec:question} and~\ref{sec:principal}, and Theorem~\ref{thm:curves} in Section~\ref{sec:curves}.

\medskip
This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. What is taken from the literature is credited at its place. The new results have not yet been reviewed and understood in full by a human reader.

\section{Lemmas on polynomials and sets}\label{sec:polynomials}

Let \(m\) be the degree of \(P\), and let \(\cP\) be the space of all polynomials of degree at most \(m\) in \(n\) variables. All norms on \(\cP\) are equivalent. So there is a number \(C\) that depends only on \(m\) and \(n\) with
\begin{equation}\label{e:growth}
\max\{|q(w)|:w\in W,\ |w|\le st\}\le C\,s^m\max\{|q(w)|:w\in W,\ |w|\le t\}
\end{equation}
for all \(q\in\cP\), all vector spaces \(W\subseteq\RR^n\), \(t>0\) and \(s\ge1\). Moreover, \(\tilde P(\xi,t)\ge c\) for all \(\xi\) and all \(t\ge1\) with a number \(c>0\), since a derivative of \(P\) is a constant different from \(0\).

\begin{lemma}\label{lem:growth}
Let \(V\) be a vector space that is not a carrier of \(P\) in the direction \(\theta\). There are positive numbers \(a,b,\delta,t_1\) with \(\tilde P_{V^\perp}(\xi,t)\ge b\,\tilde P(\xi,t)\) for all \(t\ge t_1\) and all \(\xi\in\RR^n\) with \(|\xi|\ge t^a\) and \(\bigl|\frac\xi{|\xi|}-\theta\bigr|<\delta\).
\end{lemma}

\begin{proof}
This is a variant of \cite[Lemma~11.3.9]{HorII}. Let \(\delta>0\) be such that the left side of \eqref{e:carrier} is larger than \(b>0\). For \(t>1\) let \(g(t)\) be the supremum of \(|\xi|\) for all \(\xi\) with \(\bigl|\frac\xi{|\xi|}-\theta\bigr|<\delta\) and \(\tilde P_{V^\perp}(\xi,t)<b\,\tilde P(\xi,t)\), and \(g(t)=0\) if there is no such \(\xi\). This number is finite. By the theorem of Tarski and Seidenberg \(g\) is a semialgebraic function. So \(g(t)<t^a\) for large \(t\) if \(a\) is large \cite[Appendix~A.2]{HorII}.
\end{proof}

The next lemma is used for Corollary~\ref{cor:plane} and in Section~\ref{sec:curves}, and its proof once more for Proposition~\ref{prop:codimension}.

\begin{lemma}\label{lem:orthogonal}
If \(V\) is a carrier of \(P\) in the direction \(\theta\), then so is \(V\cap\theta^\perp\).
\end{lemma}

\begin{proof}
Let \(W=V^\perp\). If \(\theta\in W\), then \(V\cap\theta^\perp=V\). Let \(\theta\notin W\), let \(\delta'>0\) be small and \(\eps>0\). By \eqref{e:carrier} there are a \(t>1\) and a sequence \(\xi_j\to\infty\) with \(\xi_j/|\xi_j|\to\theta'\), \(|\theta'-\theta|\le\delta'\) and \(\tilde P_W(\xi_j,t)\le\eps\tilde P(\xi_j,t)\). We may assume that the polynomials \(P(\xi_j+\,\cdot\,)/\tilde P(\xi_j,t)\) converge to a polynomial \(Q\). Then \(Q(\zeta+r\theta')=Q(\zeta)\) for all \(r\in\RR\) \cite[Theorem~10.2.8]{HorII}. Every vector in \(W+\RR\theta\) of length at most \(t\) is of the form \(w+r\theta\) with \(w\in W\) and \(|w|,|r|\le C't\), where \(C'\) does not depend on \(t\), \(\eps\) and \(\delta'\). We have \(Q(w+r\theta')=Q(w)\), and this is at most \(C''\eps\) by \eqref{e:growth}. The derivatives of \(Q\) at the points between \(w+r\theta\) and \(w+r\theta'\) are at most \(C''/t\), because \(|Q|\le1\) in the ball with the radius \(t\). Hence \(|Q(w+r\theta)|\le C''\eps+C'C''\delta'\). So for every \(\delta>\delta'\) the left side of \eqref{e:carrier} for \(V\cap\theta^\perp\), whose orthogonal space is \(W+\RR\theta\), is at most \(C''\eps+C'C''\delta'\). Since \(\eps\) and \(\delta'\) are arbitrary, it is \(0\).
\end{proof}

\begin{lemma}\label{lem:balls}
Let \(F\) be a closed subset of the open set \(X\), let \(V\) be a vector space and \(x\in F\). If \(F\) does not contain the connected component \(Y\) of \((x+V)\cap X\) with \(x\in Y\), then there are an open ball \(B\subset X\setminus F\) and a point \(x_0\in F\cap\partial B\) such that the normal of \(\partial B\) at \(x_0\) is not orthogonal to~\(V\).
\end{lemma}

\begin{proof}
The set \(Y\cap F\) is not empty, closed in \(Y\) and different from \(Y\). So it has a boundary point \(x_1\) in \(Y\). Let \(\varrho>0\) be such that the ball with the centre \(x_1\) and the radius \(2\varrho\) is contained in \(X\), and let \(y_1\in Y\setminus F\) with \(|y_1-x_1|<\varrho\). We write \(z=z_V+z_\perp\) for the decomposition of \(z\in\RR^n\) in \(V\oplus V^\perp\). Let \(r\in(0,|y_1-x_1|)\) be such that the closed ball with the centre \(y_1\) and the radius \(r\) does not meet \(F\). For \(s\ge r\) let \(G_s\) be the set of all \(y_1+z\) with \(|z_V|^2/s^2+|z_\perp|^2/r^2<1\). For \(s\le|y_1-x_1|\) its closure is contained in \(X\). For \(s=r\) the closure of \(G_s\) does not meet \(F\), and for \(s=|y_1-x_1|\) it contains \(x_1\in F\). Let \(s_0\) be the smallest number for which the closure of \(G_{s_0}\) contains a point \(x_0=y_1+z\) of \(F\). Then \(G_{s_0}\cap F=\varnothing\) and \(z_V\ne0\), because the points with \(z_V=0\) belong to the closed ball with the radius \(r\). So the normal of the ellipsoid \(\partial G_{s_0}\) at \(x_0\) has the component \(2z_V/s_0^2\ne0\) in \(V\). Now we take for \(B\) a small ball in \(G_{s_0}\) that touches \(\partial G_{s_0}\) at \(x_0\).
\end{proof}

\section{Gaussian test functions}\label{sec:gauss}

\subsection{The transform}

For \(v\in\cE'(\RR^n)\), \(\xi\in\RR^n\), \(t>0\) and \(z\in\CC^n\) let
\begin{equation}\label{e:transform}
T_tv(\xi,z)=v\bigl(e^{-i\langle x,\xi\rangle-\frac t2(x-z)^2}\bigr),\qquad\zeta^2=\zeta_1^2+\dots+\zeta_n^2\quad(\zeta\in\CC^n) .
\end{equation}
This is an entire function of \(z\), and for \(y,w\in\RR^n\)
\begin{equation}\label{e:shift}
|T_tv(\xi,y-iw)|=e^{t|w|^2/2}\,|T_tv(\xi+tw,y)| .
\end{equation}
If \(v\) has the order \(k\), then \(|T_tv(\xi,y)|\le C(1+|\xi|+t)^k\) for \(y\in\RR^n\). If \(y\) belongs to a compact set that does not meet \(\supp v\), then
\begin{equation}\label{e:away}
|T_tv(\xi,y)|\le C(1+|\xi|+t)^k\,e^{-ct}
\end{equation}
with a number \(c>0\). Let \(G_t(\omega)=(2\pi t)^{-n/2}e^{-|\omega|^2/2t}\). The Fourier transform of \(G_t\) is \(e^{-\frac t2|x|^2}\), and therefore
\begin{equation}\label{e:fourier}
T_tv(\xi,y)=\int_{\RR^n}G_t(\omega)\,e^{i\langle y,\omega\rangle}\,\hat v(\xi+\omega)\,d\omega .
\end{equation}

\subsection{Sequences of frequencies}

From now on let \(X\), \(\theta\) and \(u\) be as in Theorem~\ref{thm:smallest}, \(f=P(D)u\) and \(F=\WF_\theta(u)\). Let \(\cS\) be the set of all sequences \(s=(\xi_j,t_j)\) in \(\RR^n\times(0,\infty)\) with
\begin{equation}\label{e:slow}
|\xi_j|\to\infty,\qquad\frac{\xi_j}{|\xi_j|}\to\theta,\qquad\frac{t_j}{\log|\xi_j|}\to\infty,\qquad\frac{t_j}{|\xi_j|^a}\to0\quad\text{for all }a>0
\end{equation}
and the following property: for every \(x\in X\) there is a \(\varphi\in C_c^\infty(X)\) with \(\varphi=1\) near \(x\) such that for every \(C>0\) there is a \(c>0\) with
\begin{equation}\label{e:rapid}
|\widehat{\varphi f}(\xi_j+\omega)|\le e^{-ct_j}\qquad(|\omega|\le Ct_j,\ j\ge1/c) ,
\end{equation}
and for every \(x\in X\setminus F\) the same is true for \(u\) in place of \(f\). So \(t_j\) grows so slowly that Fourier transforms that decrease rapidly near the direction \(\theta\) are also small on our scale. If \((\xi_j,t_j)\in\cS\), then all subsequences belong to \(\cS\), and so does every sequence \((\xi_j+\omega_j,t_j')\) with \(|\omega_j|\le Ct_j\), \(0<t_j'\le t_j\) and \(t_j'/\log|\xi_j|\to\infty\).

Let \(s=(\xi_j,t_j)\in\cS\). We call \((x,w)\in X\times\RR^n\) a \emph{regular point} of \(s\) if there is a \(c>0\) with
\begin{equation}\label{e:regular}
|T_{t_j}(\chi u)(\xi_j+t_jw',y)|\le e^{-ct_j}\qquad(|y-x|<c,\ |w'-w|<c,\ j\ge1/c) ,
\end{equation}
where \(\chi\in C_c^\infty(X)\) is \(1\) near \(x\). By \eqref{e:away} this does not depend on \(\chi\). Let \(A_s\) be the set of all \((x,w)\in X\times\RR^n\) that are not regular points of \(s\), and let \(F_s\) be the set of all \(x\) with \((x,0)\in A_s\). These sets are closed in \(X\times\RR^n\) and in \(X\). If \((x,w)\in A_s\), then after passing to a subsequence there are sequences \(y_j\to x\) and \(w_j\to w\) with
\begin{equation}\label{e:singular}
\frac1{t_j}\log|T_{t_j}(\chi u)(\xi_j+t_jw_j,y_j)|\to0 ,
\end{equation}
since the upper limit is always at most \(0\). Then \((x,w)\in A_{s'}\) for this subsequence \(s'\) and all its subsequences.

\begin{lemma}\label{lem:sequences}
We have \(F_s\subseteq F\) for all \(s\in\cS\). For every \(x_0\in F\) there is an \(s\in\cS\) with \(x_0\in F_s\).
\end{lemma}

\begin{proof}
Let \(x\in X\setminus F\), and let \(\varphi\) be the function in the definition of \(\cS\). In \eqref{e:fourier} for \(v=\varphi u\), \(\xi=\xi_j+t_jw'\) and \(t=t_j\) the integral over \(|\omega|\ge t\) is at most \(C|\xi|^ke^{-t/4}\). In the other part we use \eqref{e:rapid} for \(u\). So \((x,0)\) is a regular point of \(s\).

There are countably many functions \(\varphi_i\in C_c^\infty(X)\) such that \(\widehat{\varphi_if}\) decreases rapidly in a conic neighbourhood of \(\theta\) and every \(x\in X\) is an interior point of one of the sets \(\{\varphi_i=1\}\). In the same way we choose countably many functions for \(u\) and \(X\setminus F\). So there is an increasing function \(M:[1,\infty)\to[1,\infty)\) with \(M(r)\to\infty\) and \(M(r)\le1+\log r\) such that for each of these functions the transform of \(\varphi_if\) or \(\varphi_iu\) is at most \(|\xi|^{-M(|\xi|)}\) if \(|\xi|\) is large enough and \(\xi/|\xi|\) is close enough to \(\theta\). Therefore a sequence with \eqref{e:slow} belongs to \(\cS\) if \(t_j\le\frac12M\bigl(\frac12|\xi_j|\bigr)\log|\xi_j|\) for all large \(j\).

Let \(x_0\in F\) and \(\chi\in C_c^\infty(X)\) with \(\chi=1\) near \(x_0\). For every large integer \(i\) let \(\varphi\in C_c^\infty(X)\) be a function with \(\varphi(x_0)\ne0\) whose support is contained in the ball \(|x-x_0|<\frac1{2i}\). Since \(x_0\in F\), there are a number \(N\) and arbitrarily large \(\xi\) with \(\bigl|\frac\xi{|\xi|}-\theta\bigr|<\frac1i\) and \(|\widehat{\varphi u}(\xi)|\ge|\xi|^{-N}\). Let \(t=\frac14M\bigl(\frac14|\xi|\bigr)\log|\xi|\). Since \(\int e^{-\frac t2|x-y|^2}\,dy=(2\pi/t)^{n/2}\), Fourier's formula for \(\varphi\) gives
\[
\widehat{\varphi u}(\xi)=(2\pi)^{-n}\Bigl(\frac t{2\pi}\Bigr)^{n/2}\int_{\RR^n}\Bigl(\int_{\RR^n}\hat\varphi(\omega)\,T_t(\chi u)(\xi-\omega,y)\,d\omega\Bigr)dy .
\]
The inner integral is \((2\pi)^nT_t(\varphi u)(\xi,y)\). For \(|y-x_0|\ge\frac1i\) it is at most \(C|\xi|^ke^{-ct(1+|y|^2)}\), where \(k\) is the order of \(\chi u\). The part with \(|\omega|\ge|\xi|^{1/2}\) is smaller than any power of \(1/|\xi|\), because \(\hat\varphi\) decreases rapidly. Since \(t/\log|\xi|\to\infty\) for \(|\xi|\to\infty\), both contributions are smaller than \(\frac14|\xi|^{-N}\) if \(|\xi|\) is large. So there are \(y\) and \(\omega\) with \(|y-x_0|<\frac1i\), \(|\omega|\le|\xi|^{1/2}\) and \(|T_t(\chi u)(\xi-\omega,y)|\ge|\xi|^{-N-1}\). If \(|\xi|\) is large enough, then the right side is at least \(e^{-t/i}\). We write \(\xi_i=\xi-\omega\) and \(t_i=t\). The sequence \(s=(\xi_i,t_i)\) belongs to \(\cS\), and \(x_0\in F_s\).
\end{proof}

\subsection{A change of the scale}

The next lemma is the main step. It says that after a change of the scale \(F_s\) behaves like the support of a distribution.

\begin{lemma}\label{lem:scale}
Let \(s=(\xi_j,t_j)\in\cS\) and \(x_0\in F_s\). If we replace \(s\) by a subsequence, then there is a sequence \(e_j\to0\) with the following properties. Let \(\eps_j\to0\) and \(\eps_j\ge e_j\) for all \(j\). Then \(s'=(\xi_j,\eps_jt_j)\) belongs to \(\cS\), and
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(x_0\in F_{s'}\);
\item if \(B\subset X\setminus F_s\) is an open ball with \(x_0\in\partial B\) and if the vector \(\nu\) is orthogonal to \(\partial B\) at \(x_0\), then \((x_0,\nu)\in A_{s'}\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We replace \(s\) by a subsequence with \eqref{e:singular} for \((x,w)=(x_0,0)\). So there are \(y_j\to x_0\), \(w_j\to0\) and \(c_j\to0\) with \(|T_{t_j}(\chi u)(\xi_j+t_jw_j,y_j)|\ge e^{-c_jt_j}\). For \(0<\eps\le\frac12\) we get as in \eqref{e:fourier}
\[
T_tv(\xi,y)=\int_{\RR^n}G_{(1-\eps)t}(\omega)\,e^{i\langle y,\omega\rangle}\,T_{\eps t}v(\xi+\omega,y)\,d\omega .
\]
Let \(\varrho_j\to0\) be a sequence in \((0,1]\) such that \(\varrho_j^2t_j\) grows faster than \(c_jt_j\) and \(\log|\xi_j|\). If \(j\) is large and \(\eps_j\in(0,\frac12]\), then the part of this integral with \(|\omega|\ge\varrho_jt_j\) is smaller than \(\frac12e^{-c_jt_j}\) for \(\xi=\xi_j+t_jw_j\), \(y=y_j\) and \(t=t_j\). So there is an \(\omega_j\) with \(|\omega_j|\le\varrho_jt_j\) and
\[
|T_{\eps_jt_j}(\chi u)(\xi_j+t_jw_j+\omega_j,y_j)|\ge\tfrac12\,e^{-c_jt_j} .
\]
Let \(e_j=(|w_j|+\varrho_j)^{1/2}\). If \(\eps_j\ge e_j\) and \(\eps_j\to0\), then \(\eps_j\ge\varrho_j^2\), and so \(s'\in\cS\). We have \(c_j/\eps_j\to0\) and \(t_jw_j+\omega_j=\eps_jt_jw_j'\) with \(w_j'\to0\). Hence \(x_0\in F_{s'}\).

(b) By \eqref{e:shift} we have to study \(T_{\eps_jt_j}(\chi u)(\xi_j,z)\) for \(z\) near \(x_0-i\nu\). We may assume that \(\nu\ne0\), and we write \(\nu=-\tau\nu_1\), where \(\nu_1\) is the unit vector that points into \(B\) and \(\tau\in\RR\). Let \(R>0\) be so small that the ball with the centre \(x_0+R\nu_1\) and the radius \(R\) is contained in \(B\) and that \(\chi=1\) at all points whose distance from \(x_0\) is at most \(3R\). For \(\eps\in(0,\frac12]\) and \(\kappa=\frac{\eps t}{1-\eps}\) the formula for the convolution of two Gaussian functions gives
\[
T_{\eps t}v(\xi,z)=\Bigl(\frac{t+\kappa}{2\pi}\Bigr)^{n/2}\int_{\RR^n}e^{-\frac\kappa2(y'-z)^2}\,T_tv(\xi,y')\,dy' .
\]
Let \(z=y-iw\) with \(|y-x_0|\le R\) and \(|w|\le C\). For every \(\delta>0\) there is a \(c>0\) with \(|T_{t_j}(\chi u)(\xi_j,y')|\le e^{-ct_j}\) for all large \(j\) and all \(y'\) with \(|y'-x_0|\le2R\) whose distance from \(F_s\) is at least \(\delta\). Since \(\eps_j\to0\), the contribution of these \(y'\) is at most \(e^{-ct_j/2}\) for large \(j\). For all other \(y'\) we have \(|y'-y|\ge\min(R,\dist(y,F_s)-\delta)\). Therefore
\begin{equation}\label{e:distance}
\limsup_{j\to\infty}\frac1{\eps_jt_j}\log|T_{\eps_jt_j}(\chi u)(\xi_j,y-iw)|\le\tfrac12|w|^2-\tfrac12\min(R,\dist(y,F_s))^2
\end{equation}
uniformly for these \(y\) and \(w\). For \(\sigma\in\CC\) with \(|\re\sigma|<R\) let
\[
\psi(\sigma)=\tfrac12\re\sigma^2+\limsup_{j\to\infty,\ z\to x_0+\sigma\nu_1}\frac1{\eps_jt_j}\log|T_{\eps_jt_j}(\chi u)(\xi_j,z)| .
\]
This function is subharmonic. For it is upper semicontinuous, the logarithm of the absolute value of a holomorphic function has the mean value inequality, and by Fatou's lemma this carries over to the upper limit. By (a) \(\psi(0)=0\). If \(0\le\re\sigma<R\), then the distance of \(x_0+(\re\sigma)\nu_1\) from \(F_s\) is at least \(\re\sigma\). Since \(\re\sigma^2=(\re\sigma)^2-(\im\sigma)^2\), we get from \eqref{e:distance}
\[
\psi(\sigma)\le0\quad(0\le\re\sigma<R),\qquad\psi(\sigma)\le\tfrac12(\re\sigma)^2\quad(-R<\re\sigma<0) .
\]
We claim that \(\psi(\sigma)=0\) for \(0<\re\sigma<R\). Then \(\psi(i\tau)=0\) by upper semicontinuity. So the upper limit for \(z\to x_0+i\tau\nu_1=x_0-i\nu\) is \(\frac12|\nu|^2\), and by \eqref{e:shift} this means that \((x_0,\nu)\in A_{s'}\).

If the claim is false, then \(\psi(\sigma)<0\) for all \(\sigma\) with \(0<\re\sigma<R\) by the maximum principle. Let \(0<r<R\), and for small \(a>0\) let \(D_a\) be the half-disc of all \(\sigma\) with \(\re\sigma>-a\) and \(|\sigma+a|<r\). The function
\[
b(\sigma)=\re\bigl(\sigma'+\sigma'^3/r^2\bigr),\qquad\sigma'=\sigma+a,
\]
is harmonic. It is \(0\) for \(\re\sigma'=0\), and for \(\sigma'=re^{i\phi}\) it is \(r(\cos\phi+\cos3\phi)=2r\cos\phi\cos2\phi\). This is at most \(2r\), and it is not positive for \(\frac\pi4\le|\phi|\le\frac\pi2\). For small \(a\) the points of the arc with \(|\phi|\le\frac\pi4\) belong to a compact subset of the strip \(0<\re\sigma<R\) that does not depend on \(a\). By upper semicontinuity \(\psi\le-c_0\) there with some \(c_0>0\). So on the boundary of \(D_a\) we have \(\psi\le\frac{a^2}2-\frac{c_0}{2r}\,b\), and by the maximum principle this is also true in \(D_a\). For \(\sigma=0\) we get \(0\le\frac{a^2}2-\frac{c_0}{2r}\bigl(a+\frac{a^3}{r^2}\bigr)\). This is a contradiction if \(a\) is small.
\end{proof}

\section{Proof of Theorem~\ref{thm:smallest}}\label{sec:smallest}

\subsection{Limits of the operator}

We say that a sequence \(s=(\xi_j,t_j)\in\cS\) \emph{converges} to the polynomial \(q\) if \(P(\xi_j+t_j\zeta)/\tilde P(\xi_j,t_j)\to q(\zeta)\) for all \(\zeta\). These polynomials belong to a compact subset of \(\cP\setminus\{0\}\). So every \(s\in\cS\) has a convergent subsequence, and \(q\ne0\).

\begin{lemma}\label{lem:division}
If \(s\in\cS\) converges to \(q\) and \((x,w)\in A_s\), then \(q(w)=0\).
\end{lemma}

\begin{proof}
The sequence \((\xi_j+t_jw,t_j)\) converges to a multiple of \(q(w+\zeta)\). So we may assume that \(w=0\). Suppose that \(q(0)\ne0\). Since \(\tilde P(\xi,t)\) has a positive lower bound for \(t\ge1\), there are \(\gamma\in(0,1]\) and \(b>0\) with \(|P(\xi_j+t_j\zeta)|\ge b\) for all \(\zeta\in\CC^n\) with \(|\zeta|\le3\gamma\) and all large \(j\). Let \(\varphi\) be the function in \eqref{e:rapid} for the point \(x\), let \(\chi\in C_c^\infty(X)\), and let \(\varrho>0\) be such that \(\varphi=\chi=1\) at all points whose distance from \(x\) is at most \(2\varrho\). Let \(|w'|\le\gamma\), \(|y-x|\le\frac\varrho2\), \(\xi=\xi_j+t_jw'\), \(t=t_j\) and
\[
h(x')=\int_{|\omega|\le\gamma t}G_t(\omega)\,\frac{e^{-i\langle x',\xi+\omega\rangle+i\langle y,\omega\rangle}}{P(\xi+\omega)}\,d\omega .
\]
Since \(P(-D)e^{-i\langle x',\eta\rangle}=P(\eta)e^{-i\langle x',\eta\rangle}\), we have \(P(-D)h=e^{-i\langle x',\xi\rangle-\frac t2|x'-y|^2}-R\), where \(R\) is the integral over \(|\omega|>\gamma t\) of the same function without the denominator. The derivatives of \(R\) are at most powers of \(|\xi|\) times \(e^{-\gamma^2t/4}\). With \(v=P(D)(\chi u)-\varphi f\) we get
\[
T_t(\chi u)(\xi,y)=(\varphi f)(h)+v(h)+(\chi u)(R) .
\]
By \eqref{e:rapid} the first term is \(O(e^{-ct})\), because it is an integral over \(\widehat{\varphi f}(\xi+\omega)\). The distribution \(v\) has compact support and is \(0\) at the points whose distance from \(x\) is less than \(2\varrho\). So it remains to estimate \(h\) and its derivatives for all \(x'\) in a compact set with \(|x'-y|\ge\varrho\). Let \(\beta\in(0,1]\) be so small that \(\beta|x'-y|\le\gamma\) there. The integrand is a holomorphic function of \(\omega\) for \(|\omega|<2\gamma t\). By Stokes' formula we can replace \(\omega\) by \(\omega-i\psi(\omega)\beta t(x'-y)\) with a smooth function \(\psi\), \(0\le\psi\le1\), such that \(\psi=1\) for \(|\omega|\le\gamma t/2\), \(\psi=0\) for \(|\omega|\ge\gamma t\) and \(|\psi'|\le C/t\). Then the absolute value of \(G_t(\omega)e^{-i\langle x'-y,\omega\rangle}\), where now \(|\omega|^2\) in \(G_t\) is replaced by \(\omega_1^2+\dots+\omega_n^2\), is at most
\[
(2\pi t)^{-n/2}\exp\Bigl(-\frac{|\omega|^2}{2t}-\frac{\psi\beta t}2\,|x'-y|^2\Bigr) .
\]
So the derivatives of \(h\) at these points are at most powers of \(|\xi|\) times \(e^{-\beta\varrho^2t/2}+e^{-\gamma^2t/8}\), and \(v(h)=O(e^{-ct})\) with some \(c>0\). Hence \((x,0)\) is a regular point of \(s\), a contradiction.
\end{proof}

For a polynomial \(q\) let \(V_q\) be the space of all \(\eta\in\RR^n\) with \(q(\zeta+\eta)=q(\zeta)\) for all \(\zeta\). So \(q\) depends only on the projection of \(\zeta\) to \(V_q^\perp\).

\begin{lemma}\label{lem:lowest}
Let \(s=(\xi_j,t_j)\in\cS\) converge to \(q\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(w\in\RR^n\) with \(q(w)=0\), and let \(h\) be the homogeneous part of the lowest degree of the polynomial \(\zeta\mapsto q(w+\zeta)\). There is a sequence \(e_j\to0\) such that \((\xi_j+t_jw,\eps_jt_j)\) converges to a multiple of \(h\) for all sequences \(\eps_j\to0\) with \(\eps_j\ge e_j\) and \(\eps_jt_j/\log|\xi_j|\to\infty\).
\item If \(q\) is homogeneous and \(w\notin V_q\) in \textup{(a)}, then \(V_h^\perp\) is a proper subspace of \(V_q^\perp\).
\item If \(q\) is homogeneous of positive degree, then \(V_q^\perp\) is a carrier of \(P\) in the direction \(\theta\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let \(l\) be the degree of \(h\). We have \(q(w+\eps\zeta)=\eps^l(h(\zeta)+O(\eps))\). If \(\eps_j\to0\) so slowly that the difference of \(P(\xi_j+t_jw+t_j\zeta)/\tilde P(\xi_j,t_j)\) and \(q(w+\zeta)\), divided by \(\eps_j^l\), tends to \(0\), then \(\eps_j^{-l}P(\xi_j+t_jw+\eps_jt_j\zeta)/\tilde P(\xi_j,t_j)\to h(\zeta)\).

(b) If \(\eta\in V_q\), then \(q(w+\eps(\zeta+\eta))=q(w+\eps\zeta)\) for all \(\eps\), and so \(\eta\in V_h\). If \(q\) is homogeneous of the degree \(d\), then for \(a\in\RR\) and small \(\eps>0\)
\[
q(w+\eps(\zeta+aw))=(1+\eps a)^d\,q\Bigl(w+\frac{\eps\zeta}{1+\eps a}\Bigr) .
\]
The terms of the lowest order in \(\eps\) give \(h(\zeta+aw)=h(\zeta)\). So \(V_h\) contains \(V_q\) and \(w\notin V_q\).

(c) For \(\eta\in V_q\) we have \(q(\eta)=q(0)=0\). So \(\tilde P_W(\xi_j,t_j)/\tilde P(\xi_j,t_j)\to0\) for \(W=V_q\). By \eqref{e:slow} \(t_j\to\infty\), and \(|\xi_j|\ge t_j^a\) for every \(a\) and all large \(j\). So Lemma~\ref{lem:growth} shows that \(W^\perp\) is a carrier in the direction \(\theta\).
\end{proof}

\subsection{The smallest space}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:smallest}}]
Let \(x\in F\). By Lemma~\ref{lem:sequences} there is an \(s=(\xi_j,t_j)\in\cS\) with \(x\in F_s\), and we may assume that \(s\) converges to a polynomial \(q\) and that Lemma~\ref{lem:scale} is true for \(s\) and \(x\) without passing to a subsequence. By Lemma~\ref{lem:division} \(q(0)=0\). Let \(\eps_j\to0\) sufficiently slowly. Then \(s'=(\xi_j,\eps_jt_j)\) converges to a homogeneous polynomial of positive degree by Lemma~\ref{lem:lowest}(a), and \(x\in F_{s'}\) by Lemma~\ref{lem:scale}(a).

So there are pairs \((s,x)\) such that \(s\in\cS\) converges to a homogeneous polynomial \(q\) of positive degree and \(x\in F_s\). We choose one for which the dimension of \(V=V_q^\perp\) is as small as possible. By Lemma~\ref{lem:lowest}(c) \(V\) is a carrier in the direction \(\theta\). We show that \(F_s\) contains the component \(Y\) of \((x+V)\cap X\) with \(x\in Y\). Since \(F_s\subseteq F\), this proves the theorem.

Suppose that \(Y\) is not contained in \(F_s\). By Lemma~\ref{lem:balls} there are an open ball \(B\subset X\setminus F_s\) and a point \(x_0\in F_s\cap\partial B\) such that the normal \(\nu\) of \(\partial B\) at \(x_0\) is not orthogonal to \(V\). This means that \(\nu\notin V_q\). We replace \(s\) by a subsequence and choose \(\eps_j\to0\) so slowly that Lemma~\ref{lem:scale} can be used for \(x_0\) and that \(s'=(\xi_j,\eps_jt_j)\) converges to a multiple of \(q\). This is possible by Lemma~\ref{lem:lowest}(a) with \(w=0\), because \(q\) is homogeneous. By Lemma~\ref{lem:scale}(b) \((x_0,\nu)\in A_{s'}\), and so \(q(\nu)=0\) by Lemma~\ref{lem:division}. Let \(h\) be the homogeneous part of the lowest degree of \(q(\nu+\zeta)\). We have \(x_0\in F_{s''}\) for \(s''=(\xi_j+\eps_jt_j\nu,\eps_jt_j)\). By Lemma~\ref{lem:scale}(a) and Lemma~\ref{lem:lowest}(a) there are a subsequence and a sequence \(\eps_j'\to0\) such that \(s'''=(\xi_j+\eps_jt_j\nu,\eps_j'\eps_jt_j)\) converges to a multiple of \(h\) and \(x_0\in F_{s'''}\). By Lemma~\ref{lem:lowest}(b) the dimension of \(V_h^\perp\) is smaller than the one of \(V\). This contradicts the choice of \(s\).
\end{proof}

\section{The minimum principle}\label{sec:minimum}

\begin{theorem}\label{thm:barrier}
Let \(X\subseteq\RR^n\) be open, \(u\in\cD'(X)\), \(F=\WF_\theta(u)\) and \(G=\WF_\theta(P(D)u)\). Let \(d\) be a continuous real function on \(X\) that satisfies the minimum principle in \(x+V\) for all \(x\in\RR^n\) and all carriers \(V\) of \(P\) in the direction \(\theta\). If \(K\subset X\) is compact and \(F\cap K\ne\varnothing\), then the minimum of \(d\) on \(F\cap K\) is taken at a point of \(G\cup\partial K\).
\end{theorem}

\begin{proof}
Let \(m_0\) be the minimum of \(d\) on the compact set \(F\cap K\cap(G\cup\partial K)\), or \(m_0=\infty\) if this set is empty. Suppose that \(d(x)<m_0\) for some \(x\in F\cap K\). Let \(X'\) be the open set of all \(x\) in the interior of \(K\) with \(x\notin G\) and \(d(x)<m_0\). It meets \(F\). So Theorem~\ref{thm:smallest} for \(X'\) gives a component \(Y\) of \((x+V)\cap X'\) with \(Y\subseteq F\), where \(V\) is a carrier in the direction \(\theta\). Let \(K'\) be the closure of \(Y\). It is a compact subset of \(F\cap K\). The points of its boundary in \(x+V\) do not belong to \(X'\), because \(Y\) is a component and open in \(x+V\). So they belong to \(G\cup\partial K\), or \(d\ge m_0\) there. In both cases \(d\ge m_0\). But \(d<m_0\) on \(Y\). This contradicts the minimum principle for \(K'\). (For \(m_0=\infty\) we would get a compact set \(K'\ne\varnothing\) without boundary points in \(x+V\), and this is impossible, because \(V\ne\{0\}\).)
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:convex}}]
(a)\(\Rightarrow\)(b) is \cite[Corollary~11.3.2]{HorII}. Let (b) be true. The open set \(X\) is \(P\)-convex for singular supports if and only if for all \(\mu\in\cE'(X)\) the sets \(\ssupp\mu\) and \(\ssupp P(-D)\mu\) have the same distance from \(\RR^n\setminus X\) \cite[Theorem~10.7.3]{HorII}, where the empty set has the distance \(\infty\). For \(X=\RR^n\) this is clear. Let \(X\ne\RR^n\) and \(\mu\in\cE'(X)\), and let \(\delta\) be the distance of \(\ssupp P(-D)\mu\) from \(\RR^n\setminus X\). By \eqref{e:carrier} the carriers of the polynomial \(P(-\zeta)\) in the direction \(-\theta\) are the carriers of \(P\) in the direction \(\theta\). So for every unit vector \(\theta\) we can use Theorem~\ref{thm:barrier} for the operator \(P(-D)\), the direction \(-\theta\), the function \(d=d_X\) and a compact neighbourhood \(K\subset X\) of \(\supp\mu\). If \(F=\WF_{-\theta}(\mu)\) is not empty, then the minimum of \(d_X\) on \(F\) is taken at a point of \(\ssupp P(-D)\mu\), and so \(d_X\ge\delta\) on \(F\). Since \(\ssupp\mu\) is the union of these sets, its distance from \(\RR^n\setminus X\) is at least \(\delta\). It is not larger than \(\delta\), because \(\ssupp P(-D)\mu\subseteq\ssupp\mu\).

The last statement of the theorem follows from \cite[Corollary~10.7.10]{HorII}.
\end{proof}

It is enough to require (b) for the carriers that contain no smaller carrier. For if \(V\subseteq V_1\) and \(d\) satisfies the minimum principle in all \(x+V\), then it satisfies it in all \(x+V_1\): if the minimum of \(d\) on \(K\subset x+V_1\) is taken at \(x_1\), then it is also taken at a boundary point of \(K\cap(x_1+V)\) in \(x_1+V\), and this is a boundary point of \(K\).

\begin{corollary}[H\"ormander \cite{Hor70}, Kalmes \cite{Kal11}]\label{cor:plane}
Let \(n=2\). If the open set \(X\subseteq\RR^2\) is \(P\)-convex for supports, then it is \(P\)-convex for singular supports.
\end{corollary}

This was a conjecture of Tr\`eves \cite[p.~389]{Tre66}. For operators without multiple real characteristics Neymark \cite[p.~443]{Ney65} proved it. In general it is a theorem of H\"ormander \cite[Corollary~7.3]{Hor70}, and Kalmes \cite{Kal11} found another proof.

\begin{proof}
Let \(V\) be a carrier in the direction \(\theta\). By Lemma~\ref{lem:orthogonal} \(V\cap\theta^\perp\) is a carrier. So it is not \(\{0\}\), and \(V\) contains the line \(\theta^\perp\). Moreover, \(P_m(\theta)=0\) for the principal part \(P_m\) of \(P\). For otherwise \(P(\xi+w)/P(\xi)\to1\) for \(\xi\to\infty\) near the direction \(\theta\), locally uniformly in \(w\), and the quotient in \eqref{e:carrier} tends to \(1\) for every \(V\). So \(\theta^\perp\) is a characteristic line. By \cite[Theorem~10.8.1]{HorII} \(d_X\) satisfies the minimum principle in all characteristic lines, and hence in \(x+V\) for all \(x\) and all carriers \(V\). Now we use Theorem~\ref{thm:convex}.
\end{proof}

\section{Examples of carriers}\label{sec:examples}

The number in \eqref{e:sigma} can be computed with the \emph{localizations of \(P\) at infinity}, the limits \(Q\) of polynomials \(P(\xi_j+\,\cdot\,)/\tilde P(\xi_j,1)\) with \(|\xi_j|\to\infty\) \cite[Definition~10.2.6]{HorII}: we have
\begin{equation}\label{e:localizations}
\sigma_P(W)=\inf_{t>1}\ \inf_Q\ \frac{\tilde Q_W(0,t)}{\tilde Q(0,t)} ,
\end{equation}
because for fixed \(t\) we can choose a sequence \(\xi_j\) for which the lower limit is reached and the polynomials converge; see \cite[Proposition~2.2]{Yam75}, where this is quoted from \cite{Hor72}, and \cite[Lemma~2]{Kal11}.

\begin{example}\label{ex:simple}
Let \(P_m\) be the principal part of \(P\), and let \(P_m'(\theta)\ne0\) for all \(\theta\in\RR^n\setminus\{0\}\) with \(P_m(\theta)=0\). Then the localizations are constants and, up to a factor, the polynomials \(Q(\zeta)=q_0+\langle v,\zeta\rangle\) with \(v=P_m'(\theta)\), \(P_m(\theta)=0\) and certain numbers \(q_0\in\CC\). If \(v\) is orthogonal to \(W\), then the quotient in \eqref{e:localizations} tends to \(0\) for \(t\to\infty\). We have \(\max(|q_0+z|,|q_0-z|)^2\ge|q_0|^2+|z|^2\), and the set of all unit vectors \(\theta\) with \(P_m(\theta)=0\) is compact. So the quotient has a positive lower bound for all these \(Q\) together if none of the vectors \(v\) is orthogonal to \(W\). So the carriers are the vector spaces that contain \(\re P_m'(\theta)\) and \(\im P_m'(\theta)\) for some \(\theta\). For real \(P_m\) Theorem~\ref{thm:convex} is then a theorem of H\"ormander \cite[Theorem~10.8.9]{HorII}.
\end{example}

For the construction of examples the following sufficient condition is useful.

\begin{lemma}\label{lem:halflines}
Let \(V\) be a vector space. If for every \(b\in\partial X\) there is a vector \(c\ne0\) in \(V\) with \(b+rc\notin X\) for all \(r\ge0\), then \(d_X\) satisfies the minimum principle in \(x+V\) for all \(x\in\RR^n\).
\end{lemma}

\begin{proof}
We may assume that \(X\ne\RR^n\). Let \(K\subset X\cap(x+V)\) be compact and not empty, and let \(d_X\) take its minimum \(\delta\) on \(K\) at \(y\). There is a \(b\in\partial X\) with \(|y-b|=\delta\). Let \(c\) be the vector for \(b\). Then \(d_X(y+rc)\le\delta\) for all \(r\ge0\) with \(y+rc\in X\). The half-line \(y+rc\) leaves \(K\) at a boundary point of \(K\) in \(x+V\), and there \(d_X\le\delta\).
\end{proof}

So \(X\) is \(P\)-convex for singular supports if this condition is satisfied for all carriers \(V\) of \(P\). This contains the theorem of Kalmes on exterior cones \cite[Theorem~9]{Kal11}. There one supposes that for every \(b\in\partial X\) there is an open convex cone \(\Gamma\ne\RR^n\) with \(\sigma_P(\RR y)\ne0\) for all \(y\in\Gamma\) such that \(b+\Gamma^\circ\) does not meet \(X\), where \(\Gamma^\circ\) is defined as in Section~\ref{ssec:curves}. Every carrier \(V\) contains a vector \(c\ne0\) of \(\Gamma^\circ\). For otherwise there is a \(y\in V^\perp\cap\Gamma\) by the theorem of Hahn and Banach, and the hyperplane \(y^\perp\supseteq V\) is a carrier.

The following example answers the question of Kalmes \cite[Remark~7]{Kal19}. The second condition in \cite[Corollary~6]{Kal19} does not follow from the first one, and without it the conclusion is not true.

\begin{proposition}\label{prop:question}
Let \(P(\tau,\xi,\sigma)=(\tau+|\xi|^2)^2+(1+|\xi|^2)\sigma^2+\sigma^4\) for \((\tau,\xi,\sigma)\in\RR\times\RR^2\times\RR\), and let \(W\) be the axis of the last variable. A hyperplane is a carrier of \(P\) if and only if it contains \(W\), but \(W\) is not a carrier. The set
\[
X=\{(t,x,s)\in\RR\times\RR^2\times\RR:s\ne0\text{ or }x_1<0\}
\]
is \(P\)-convex for singular supports, but \(d_X\) does not satisfy the minimum principle in all lines \(x+W\).
\end{proposition}

\begin{proof}
For \(\eta=(\tau,\xi,\sigma)\) let \(A=\tau+|\xi|^2\). Then
\[
P(\eta+(a,x,s))=\bigl(A+a+2\langle\xi,x\rangle+|x|^2\bigr)^2+(1+|\xi+x|^2)(\sigma+s)^2+(\sigma+s)^4 .
\]
The largest coefficient of this polynomial in \((a,x,s)\) is equivalent to \(A^2+(1+|\xi|^2)(1+\sigma^2)+\sigma^4\). If \(|\xi|\to\infty\), \(\xi/|\xi|\to e\), \(A/|\xi|\to\alpha\) and \(\sigma\to\beta\) with finite \(\alpha\) and \(\beta\), then the polynomial, divided by \(|\xi|^2\), converges to
\[
Q(a,x,s)=(\alpha+2\langle e,x\rangle)^2+(\beta+s)^2 .
\]
In the other cases, where \(\xi\) is bounded or \(A/|\xi|\) or \(\sigma\) tends to infinity, all coefficients except the constant term are small in comparison with the largest one, and the localizations are constants. For \(w=(a,x,s)\) the mean value of \(Q(tw)\) and \(Q(-tw)\) is \(\alpha^2+\beta^2+t^2(4\langle e,x\rangle^2+s^2)\), and \(\tilde Q(0,t)\le C(\alpha^2+\beta^2+t^2)\) for \(t\ge1\). For a unit vector \(e\in\RR^2\) let \(V_e\) be the plane of all vectors \((0,re,s)\) with \(r,s\in\RR\). By \eqref{e:localizations} and since the unit circle is compact, \(V\) is a carrier if and only if there is an \(e\) with \(\langle e,x\rangle=s=0\) for all \((a,x,s)\in V^\perp\), and this means that \(V_e\subseteq V\). Every vector \(x\in\RR^2\) is orthogonal to some \(e\). So a hyperplane is a carrier if and only if it contains \(W\). But the line \(W\) contains none of the planes \(V_e\).

The complement of \(X\) consists of all points \(b=(t,x,0)\) with \(x_1\ge0\). Let \(V\supseteq V_e\) be a carrier. For \(c=(0,e,0)\) or \(c=(0,-e,0)\) all points \(b+rc\) with \(r\ge0\) belong to the complement of \(X\). By Lemma~\ref{lem:halflines} and Theorem~\ref{thm:convex} the set \(X\) is \(P\)-convex for singular supports. But let \(\kappa>0\), and let \(K\) be the segment of all points \((0,(-\kappa,0),s)\) with \(|s|\le1\). It is contained in \(X\) and parallel to \(W\), and \(d_X=(\kappa^2+s^2)^{1/2}\) on \(K\). So the minimum of \(d_X\) on \(K\) is not taken at an end point.
\end{proof}

Here \(W\) has the codimension \(3\). With \(\xi\in\RR^{k-1}\) in place of \(\xi\in\RR^2\) the same proof gives an example with the codimension \(k\) for every \(k\ge3\). For smaller codimensions the condition is redundant.

\begin{proposition}\label{prop:codimension}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Only finitely many hyperplanes are carriers of \(P\) that contain no smaller carrier.
\item Let \(W\subset\RR^n\) be a vector space of codimension \(1\) or \(2\), and suppose that the hyperplanes that are carriers of \(P\) are exactly those that contain \(W\). Then \(W\) is a carrier of \(P\).
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let the hyperplane \(H\) be a carrier that contains no smaller carrier, and let \(N\) be a unit vector with \(H=N^\perp\). By \eqref{e:localizations} there are localizations \(Q_j\) of \(P\), numbers \(t_j>1\) and \(\eps_j\to0\) with \(|Q_j(rN)|\le\eps_j\tilde Q_j(0,t_j)\) for \(|r|\le t_j\). The spaces \(V_{Q_j}\), defined as in Section~\ref{sec:smallest}, are not \(\{0\}\) \cite[Theorem~10.2.8]{HorII}, and we may assume that they converge. Let \(\eta\) be a unit vector in the limit, \(\eta=\lim\eta_j\) with \(\eta_j\in V_{Q_j}\). If \(\eta\notin\RR N\), then we get as in the proof of Lemma~\ref{lem:orthogonal}, with \(\RR N\), \(\eta_j\) and \(\eta\) in place of \(W\), \(\theta'\) and \(\theta\), that \(|Q_j(w)|\le C(\eps_j+|\eta_j-\eta|)\tilde Q_j(0,t_j)\) for all \(w\in\RR N+\RR\eta\) with \(|w|\le t_j\). By \eqref{e:localizations} the space \(N^\perp\cap\eta^\perp\) is then a carrier. This is impossible, because it is a proper subspace of \(H\). So the limit of the spaces \(V_{Q_j}\) is \(\RR N\), and \(H\) is the limit of the spaces \(V_{Q_j}^\perp\).

Hence \(H\) is contained in the closure of the union of the spaces \(V_Q^\perp\) for all localizations \(Q\) of \(P\) at infinity. Gabrielov proved that this union is contained in a semialgebraic set of dimension less than \(n\) \cite[Theorem~4.5]{Gab70}. The closure of such a set is contained in an algebraic set of dimension less than \(n\), and this contains only finitely many hyperplanes.

(b) If the codimension is \(1\), then \(W\) is one of the hyperplanes that contain \(W\). Let it be \(2\). Then infinitely many hyperplanes contain \(W\). By (a) one of them, \(H\), contains a carrier \(V\ne H\). All hyperplanes that contain \(V\) are carriers. So they contain \(W\), and therefore \(W\subseteq V\). Since \(\dim V\le\dim H-1=\dim W\), we get \(V=W\).
\end{proof}

The spaces \(V_Q^\perp\) of the localizations at infinity do not show all carriers, not even if every \(Q\) is elliptic as an operator in \(V_Q^\perp\).

\begin{example}\label{ex:scales}
Let
\[
P(\xi)=\xi_3^4+\xi_3^2\xi_4^2\xi_2^2+\xi_4^4\xi_1^2+(\xi_1^2+\xi_2^2)^3\qquad(\xi\in\RR^4) .
\]
All terms are \(\ge0\). So \(\tilde P(\xi,1)\) is equivalent to \(M=a^4+a^2b^2d^2+b^4c^2+c^6+d^6\) with \(a=1+|\xi_3|\), \(b=1+|\xi_4|\), \(c=1+|\xi_1|\) and \(d=1+|\xi_2|\). Since \(ad\) and \(bd\) are at most \(M^{5/12}\) and \(abd\le M^{1/2}\), the numbers \(ab^2d^2\), \(a^2bd^2\) and \(b^3c^2=(b^4c^2)^{3/4}c^{1/2}\) are at most \(M^{11/12}\). It follows for bounded \(\zeta\) that
\[
P(\xi+\zeta)=\xi_3^4+(\xi_1^2+\xi_2^2)^3+\xi_3^2\xi_4^2\,(\xi_2+\zeta_2)^2+\xi_4^4\,(\xi_1+\zeta_1)^2+O(M^{11/12}) .
\]
Since \((\xi_3^2\xi_4^2)^2=\xi_3^4\,\xi_4^4\), the coefficient \(\xi_3^2\xi_4^2\) is small in comparison with \(M\) if \(\xi_4^4\) is. So the localizations are constants and multiples of the polynomials \(\alpha+\beta(\zeta_2+s)^2+\gamma(\zeta_1+r)^2\) with \(\alpha,\beta\ge0\), \(\gamma>0\) and \(r,s\in\RR\), and \(V_Q^\perp\) is \(\{0\}\), \(\RR e_1\) or \(\RR e_1+\RR e_2\). But the line \(\RR e_2\) is also a carrier. For if \(0<\varrho<1\), then for \(\xi=(0,0,r,\varrho r)\), \(r\to\infty\), we get multiples of
\[
Q_\varrho(\zeta)=1+\varrho^2\zeta_2^2+\varrho^4\zeta_1^2 .
\]
With \(t=\varrho^{-2}\) we have \(Q_\varrho(\zeta)\le2\) if \(\zeta_2=0\) and \(|\zeta|\le t\), but \(\tilde Q_\varrho(0,t)\ge\varrho^{-2}\). So \(\sigma_P(e_2^\perp)=0\) by \eqref{e:localizations}. In the proof of Theorem~\ref{thm:smallest} this carrier comes from points \((0,0,r_j,\varrho_jr_j)\) with \(\varrho_j\to0\) and \(\varrho_jt_j\to\infty\), for which the limit \(q\) is a multiple of \(\zeta_2^2\).

Let \(X\) be the set of all \(x\in\RR^4\) with \(x_2^2+x_3^2+x_4^2>1\). Since \(d_X\) does not depend on \(x_1\), it satisfies the minimum principle in all \(x+V_Q^\perp\) for the localizations \(Q\) that are not constant. So \(X\) is \(Q\)-convex for supports for all localizations \(Q\) \cite[Theorem~10.8.5]{HorII}. But \(X\) is not \(P\)-convex for singular supports, because \(d_X\) does not satisfy the minimum principle in all lines \(x+\RR e_2\).
\end{example}

\section{Solutions that depend on a parameter}\label{sec:parameter}

After the proof of Theorem~\ref{thm:convex} we have seen: if \(V\subseteq V_1\) and \(d_X\) satisfies the minimum principle in all \(x+V\), then it satisfies it in all \(x+V_1\). In \(\RR^n\) itself the minimum principle is always true: if \(d_X(x_1)=|x_1-b|\) with \(b\notin X\), then \(d_X\) is smaller at the points near \(x_1\) on the segment from \(x_1\) to \(b\). If \(Y\subseteq\RR^k\) is open, then we regard \(P\) as a polynomial on \(\RR^n\times\RR^k\) that does not depend on the variables of \(\RR^k\) and write \(P^+\) for it.

\begin{lemma}[{\cite[Lemma~4]{FrKa10}, \cite[Lemma~4]{Kal12b}}]\label{lem:augmented}
Let \(k\ge1\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(V\subseteq\RR^n\) is a vector space with \(\sigma_P^0(V^\perp)=0\), then \(\sigma_{P^+}((V\times\{0\})^\perp)=0\).
\item Every vector space \(V_1\subseteq\RR^n\times\RR^k\) with \(\sigma_{P^+}(V_1^\perp)=0\) contains a space \(V\times\{0\}\) with \(\sigma_P^0(V^\perp)=0\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The orthogonal space of \(V\times\{0\}\) is \(V^\perp\times\RR^k\). So the quotient in \eqref{e:numbers} for \(P^+\) and this space at the point \((\xi,\tau)\) is \(\tilde P_{V^\perp}(\xi,t)/\tilde P(\xi,t)\). For fixed \(\xi\) and \(|\tau|\to\infty\) we get \(\sigma_{P^+}(V^\perp\times\RR^k)\le\sigma_P^0(V^\perp)=0\).

(b) Let \(W\) be the projection of \(V_1^\perp\) to \(\RR^n\) and \(V=W^\perp\). Then \(V\times\{0\}\) is orthogonal to \(V_1^\perp\), and so it is contained in \(V_1\). There is a \(c\in(0,1]\) such that every \(w\in W\) with \(|w|\le c\) is the projection of a point of \(V_1^\perp\) in the unit ball. By \eqref{e:growth} there is a \(c'>0\) with
\[
\tilde P^+_{V_1^\perp}((\xi,\tau),t)\ge\tilde P_W(\xi,ct)\ge c'\,\tilde P_W(\xi,t)\ge c'\,\sigma_P^0(W)\,\tilde P(\xi,t)
\]
for all \((\xi,\tau)\) and \(t>1\). So \(0=\sigma_{P^+}(V_1^\perp)\ge c'\,\sigma_P^0(W)\).
\end{proof}

\begin{lemma}\label{lem:product}
Let \(Y\subseteq\RR^k\) be open and not empty, \(k\ge1\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(X\times Y\) is \(P^+\)-convex for singular supports, then \(P(D)\) maps \(\cD'(X\times Y)\) onto itself.
\item If \textup{(c)} in Theorem~\textup{\ref{thm:parameter}} is true, then \(X\times Y\) is \(P^+\)-convex for singular supports.
\item If \(X\times\RR\) is \(P^+\)-convex for singular supports, then \textup{(c)} in Theorem~\textup{\ref{thm:parameter}} is true.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We have to show that \(X\times Y\) is \(P^+\)-convex for supports. Let \(y\in Y\), let \(K\subset X\) be compact, and let \(K'\subset X\times Y\) be the compact set that belongs to \(K\times\{y\}\) in the definition of convexity for singular supports. If \(\varphi\in C_c^\infty(X)\) and \(\supp P(-D)\varphi\subseteq K\), then the support of \(P(-D)(\varphi\otimes\delta_y)\) is contained in \(K\times\{y\}\), and so \(\ssupp(\varphi\otimes\delta_y)\subseteq K'\). This singular support is \(\supp\varphi\times\{y\}\), since a continuous function that is \(0\) outside of \(X\times\{y\}\) is \(0\). So \(\supp\varphi\) is contained in the projection of \(K'\) to \(X\). Hence \(X\) is \(P\)-convex for supports, and then so is \(X\times Y\) \cite[Proposition~1]{FrKa10}: if \(\varphi\in C_c^\infty(X\times Y)\) and the support of \(P(-D)\varphi\) is contained in the product of the compact sets \(K_1\subset X\) and \(K_2\subset Y\), then \(\varphi(\,\cdot\,,y)=0\) for \(y\notin K_2\), and for \(y\in K_2\) the support of \(\varphi(\,\cdot\,,y)\) is contained in the compact set that belongs to \(K_1\).

(b) Let \(V_1\) be a vector space with \(\sigma_{P^+}(V_1^\perp)=0\), and let \(V\) be as in Lemma~\ref{lem:augmented}(b). Since \(d_{X\times Y}(x,y)=\min(d_X(x),d_Y(y))\), the function \(d_{X\times Y}\) satisfies the minimum principle in all spaces \((x,y)+V\times\{0\}\), and hence also in all \((x,y)+V_1\). Now we use Theorem~\ref{thm:convex}.

(c) Let \(\sigma_P^0(V^\perp)=0\). By Lemma~\ref{lem:augmented}(a) and Theorem~\ref{thm:convex} the function \(d_{X\times\RR}\) satisfies the minimum principle in all spaces \((x,0)+V\times\{0\}\). Since \(d_{X\times\RR}(x,y)=d_X(x)\), this is the statement.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:parameter}}]
(a)\(\Rightarrow\)(c). If \(P(D)\) maps \(\cD'(X\times\RR)\) onto itself, then \(X\times\RR\) is \(P^+\)-convex for singular supports, and (c) follows from Lemma~\ref{lem:product}(c). (c)\(\Rightarrow\)(b) follows from the parts (b) and (a) of the lemma if \(Y\) is not empty, and for \(Y=\varnothing\) there is nothing to prove. (b)\(\Rightarrow\)(a) is clear.
\end{proof}

If \(P(D)\) maps \(\cD'(X\times\RR)\) onto itself, then it also maps \(\cD'(X)\) onto itself. For if \(f\in\cD'(X)\), \(P(D)w=f\otimes1\) in \(X\times\RR\) and \(\chi\in C_c^\infty(\RR)\) has the integral \(1\), then \(u(\varphi)=w(\varphi\otimes\chi)\) is a solution of \(P(D)u=f\).

\section{A necessary condition for \texorpdfstring{\(P\)}{P}-convexity for supports}\label{sec:supports}

\begin{theorem}\label{thm:degenerate}
Let \(P\) be degenerate on the vector space \(W\), and let \(X\subseteq\RR^n\) be open. If \(P(D)\) maps \(C^\infty(X)\) onto itself, then \(d_X\) satisfies the minimum principle in \(x+W^\perp\) for all \(x\in\RR^n\).
\end{theorem}

If all real zeros of \(P_m\) belong to \(W\), then this condition is also sufficient \cite[Theorem~1]{Kal19}. In another form this goes back to Zachmanoglou, see \cite[Section~3]{CiKa26}. If \(P=P_1P_2\) and \(P(D)\) maps \(C^\infty(X)\) onto itself, then so does \(P_1(D)\). So it is enough here and in Theorem~\ref{thm:question}(b) that a factor of \(P\) is degenerate. H\"ormander \cite{Hor00} derives other necessary conditions from solutions of \(P(-D)u=0\) whose supports have a boundary with a given normal. We know this paper only from its review.

H\"ormander proved the theorem for \(\dim W=1\) with a solution of \(P(-D)u=0\) whose support is a half space. For larger \(W\) we need solutions whose support is, in the variables of \(W\), contained in a paraboloid. We get them as superpositions of the solutions for all half spaces that touch the paraboloid near its vertex. If \(P\) is degenerate on \(W\), then these solutions depend analytically on the normal. The superposition is analytic outside of the paraboloid, and we can subtract the analytic part.

\begin{lemma}\label{lem:null}
Let \(P\) be degenerate on \(W\), \(V=W^\perp\), let \(N\in W\) be a unit vector, \(\delta>0\) and \(b=\delta N\). There are an open ball \(B\subset W\) with the centre \(b\) and a function \(u\in C^\infty(V+B)\) with \(P(D)u=0\) and \(b\in\supp u\) such that \(|w|\le\delta\) for all \(v\in V\), \(w\in B\) with \(v+w\in\supp u\), and \(|w|=\delta\) only for \(w=b\).
\end{lemma}

\begin{proof}
Let \(Y=W\cap N^\perp\), \(d=\dim Y\), and let \(Y_\CC\) be the complexification of \(Y\). We write \(w=b+zN+q\) with \(z\in\RR\), \(q\in Y\), and we construct \(u\) such that \(z\le-|q|^2/\delta\) on the support. Then \(|w|^2=(\delta+z)^2+|q|^2\le\delta^2+z(\delta+z)\) there, and this is less than \(\delta^2\) for \(-\delta<z<0\).

\emph{Exponential solutions.} Let \(e\) and \(\mu\) be as in \eqref{e:degenerate}. There is a polynomial \(r\) with \(P_m(N+y+\eta e)=\eta^\mu r(y,\eta)\) for \(y\in Y_\CC\), \(\eta\in\CC\), and \(r(0,0)\ne0\). Let \(\varrho,\eta_0>0\) be so small that \(r\ne0\) for \(|y|\le2\varrho\), \(|\eta|\le\eta_0\). For \(s\in\CC\setminus\{0\}\) let
\[
p(\eta)=s^{-m}P(s(N+y+\eta e))=P_m(N+y+\eta e)+O(1/|s|) .
\]
By Rouch\'e's theorem there is an \(R\) such that for \(|s|\ge R\) and \(|y|\le2\varrho\) this polynomial has exactly \(\mu\) zeros \(\eta_1,\dots,\eta_\mu\) with \(|\eta_j|<\eta_0\) (counted with multiplicities) and no zeros with \(|\eta|=\eta_0\). Moreover, \(|\eta_j|\le C|s|^{-1/\mu}\). So
\begin{equation}\label{e:modes}
E(s,y,v)=\frac1{2\pi i}\int_{|\eta|=\eta_0}e^{is\eta\langle v,e\rangle}\,\frac{p'(\eta)}{p(\eta)}\,d\eta=\sum_{j=1}^\mu e^{is\eta_j\langle v,e\rangle}
\end{equation}
is holomorphic in \(s\) and \(y\), \(E(s,y,0)=\mu\), and \(|E(s,y,v)|\le\mu\,e^{C|v||s|^{1-1/\mu}}\). For fixed \(s\) and \(y\) the function \(e^{is\langle w-b,N+y\rangle}E(s,y,v)\) of \(v+w\) is a solution of \(P(D)u=0\), because \(P(D)\) multiplies the integrand in \eqref{e:modes} by \(s^mp(\eta)\), and then it is holomorphic for \(|\eta|\le\eta_0\).

\emph{The superposition.} Let \(1-\frac1\mu<\vartheta<1\). For \(s=|s|e^{i\alpha}\) with \(0\le\alpha\le\pi\) and \(|s|\ge R\) let \(f(s)=\exp\bigl(-|s|^\vartheta e^{i\vartheta(\alpha-\pi/2)}\bigr)\) and \(\kappa=e^{-i(\alpha+\pi/2)/2}\). Then \(f\) is holomorphic for \(\operatorname{Im}s>0\), \(|f(s)|\le e^{-c|s|^\vartheta}\) with some \(c>0\), and \(is\kappa^2=|s|\). Let
\begin{equation}\label{e:superposition}
I(s)=\int_{C_s}e^{is(z+\langle q,y\rangle-\frac\delta4\langle y,y\rangle)}\,E(s,y,v)\,dy,\qquad C_s=\{\kappa y':y'\in Y,\ |y'|\le\varrho\} ,
\end{equation}
where \(\langle\,\cdot\,,\,\cdot\,\rangle\) is bilinear. (For \(d=0\) we take the integrand at \(y=0\).) This is a solution of \(P(D)u=0\) in the variable \(v+w\). The exponent is equal to
\[
is\bigl(z+\tfrac1\delta|q|^2\bigr)-\tfrac{is\delta}4\langle y-y_0,y-y_0\rangle,\qquad y_0=\tfrac2\delta q .
\]
If \(z\) and \(q\) are real and small, then \(|y_0|\le\varrho\), and we can replace \(C_s\) by the set of all \(\kappa y'+\chi(y')y_0\), where \(|y'|\le\varrho\) and \(\chi\) is a smooth function with \(\chi=1\) for \(|y'|\le\frac\varrho2\) and \(\chi=0\) for \(|y'|=\varrho\). For \(|y'|\le\frac\varrho2\) the real part of the exponent is at most \(-\operatorname{Im}s\,(z+|q|^2/\delta)\), and for \(|y'|\ge\frac\varrho2\) it is at most \(-c|s|\). So
\begin{equation}\label{e:boundI}
|I(s)|\le C\bigl(e^{-\operatorname{Im}s\,(z+|q|^2/\delta)}+e^{-c|s|}\bigr)\,e^{C|v||s|^{1-1/\mu}} ,
\end{equation}
and the derivatives with respect to \(v+w\) have such bounds with additional powers of \(|s|\). Let \(\gamma\) be the path from \(-\infty\) to \(-R\) on the real axis, to \(R\) on the half circle \(|s|=R\), \(\operatorname{Im}s\ge0\), and to \(+\infty\) on the real axis. Since \(\vartheta>1-\frac1\mu\), the function \(u_1=\int_\gamma f(s)I(s)\,ds\) belongs to \(C^\infty(V+B)\) if \(B\) is small, and \(P(D)u_1=0\).

\emph{The analytic part.} The integrand in \eqref{e:superposition} is holomorphic in \(s\) and \(y\), but \(C_s\) depends on the argument of \(s\). So only the boundary of \(C_s\) contributes to \(\partial I/\partial\bar s\). There the real part of the exponent is at most \(|s|(|z|+\varrho|q|-\frac14\delta\varrho^2)\), also for complex \(z\) and \(q\). Hence \(\partial I/\partial\bar s=O(e^{-c|s|})\) for all complex \(z\) and \(q\) near \(0\), locally uniformly in \(v\), and
\[
G=2i\int_{\operatorname{Im}s>0,\,|s|>R}f(s)\,\frac{\partial I}{\partial\bar s}\,d\lambda(s)\qquad(\lambda\text{ the Lebesgue measure in }\CC)
\]
is real analytic in \(V+B\) if \(B\) is small. If \(z+|q|^2/\delta\ge0\), then the integral of \(fI\) over the half circle \(|s|=R'\), \(\operatorname{Im}s\ge0\), tends to \(0\) for \(R'\to\infty\) by \eqref{e:boundI}, and Stokes' formula gives \(u_1=G\). So \(P(D)G=0\) for \(z+|q|^2/\delta>0\), and hence in \(V+B\). Therefore \(u=u_1-G\) is a solution of \(P(D)u=0\), and \(u=0\) for \(z+|q|^2/\delta\ge0\).

\emph{The point \(b\).} Let \(v=0\) and \(q=0\). Then \(E=\mu\), and a Gaussian integral gives \(I(s)=\mu(4\pi/\delta)^{d/2}(is)^{-d/2}e^{isz}+O(e^{-c|s|})\) for small \(|z|\), where \((is)^{-1/2}=\kappa|s|^{-1/2}\). Let \(g(z)=\int_\gamma f(s)(is)^{-d/2}e^{isz}\,ds\). So \(u(b+zN)-\mu(4\pi/\delta)^{d/2}g(z)\) is an analytic function of \(z\) near \(0\). For \(z>0\) it is \(0\), because we can move \(\gamma\) to \(+i\infty\). Hence it is \(0\) for all \(z\) near \(0\). With \(s=ip\) we see that \(g(-x)\), \(x>0\), is a constant multiple of the function with the Laplace transform \(p^{-d/2}e^{-p^\vartheta}\). This is not \(O(e^{-\eps p})\) for any \(\eps>0\). So \(g(-x)\) does not vanish identically on any interval \(0<x<\eps\), and \(b\in\supp u\).
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:degenerate}}]
By a theorem of Malgrange \(X\) is \(P\)-convex for supports \cite[Theorem~10.6.6]{HorII}. Let \(V=W^\perp\), and suppose that \(\min_Kd_X<\min_{\partial K}d_X\) for a compact set \(K\subset X\cap(x+V)\). Let \(\delta\) be the minimum on \(K\). We may assume that it is taken at the point \(0\), so that \(K\subset V\). There is a \(b\notin X\) with \(|b|=\delta\). For \(y\in K\) we have \(|y-b|\ge d_X(y)\ge\delta\), and \(0\) is an interior point of \(K\) in \(V\). So \(b\) is orthogonal to \(V\), that is, \(b=\delta N\) with a unit vector \(N\in W\). The polynomial \(P(-\xi)\) is also degenerate on \(W\). Let \(B\) and \(u\) be as in Lemma~\ref{lem:null} for \(P(-D)\).

Let \(\delta<\delta_1<\min_{\partial K}d_X\). There is a \(\chi_1\in C_c^\infty(V)\) with the support in \(K\) that is \(1\) in a neighbourhood of the set of all \(y\in K\) with \(d_X(y)\le\delta_1\). Let \(\chi_2\in C_c^\infty(B)\) with \(\chi_2=1\) near \(b\). For small \(s>0\) we consider
\[
\varphi_s(v+w)=\chi_1(v)\,\chi_2(w)\,u(v+w+sN)\qquad(v\in V,\ w\in W) .
\]
If \(v\in K\), \(w\in W\) and \(|w|<d_X(v)\), then \(v+w\in X\), and \(d_X(v+w)\ge d_X(v)-|w|\). On the support of \(\varphi_s\) we have \(|w+sN|\le\delta\), and so \(|w|<\delta\) if \(s\) is small. Hence \(\varphi_s\in C_c^\infty(X)\). On the support of \(P(-D)\varphi_s\) we have \(v\in\supp d\chi_1\), and then \(d_X(v+w)\ge\delta_1-\delta\), or \(w\in\supp d\chi_2\). In the second case \(w+sN\) is not close to \(b\). So there is a \(c>0\) that does not depend on \(s\) with \(|w|\le\delta-c\), and then \(d_X(v+w)\ge c\). But the point \(b-sN\) belongs to \(\supp\varphi_s\), and its distance from \(b\) is \(s\). This is a contradiction, because the distances of \(\supp\varphi_s\) and of \(\supp P(-D)\varphi_s\) from \(\RR^n\setminus X\) are equal \cite[Theorem~10.6.3]{HorII}.
\end{proof}

\section{Comparison of the two problems}\label{sec:question}

\subsection{Sufficient conditions}

\begin{proposition}\label{prop:compare}
Let \(P\ne0\). The following statements are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every open set \(X\subseteq\RR^n\) that is \(P\)-convex for singular supports, \(P(D)\) maps \(\cD'(X\times\RR)\) onto itself.
\item \(\sigma_P(W)=0\) for all vector spaces \(W\ne\{0\}\) with \(\sigma_P^0(W)=0\).
\end{enumerate}
\end{proposition}

\begin{proof}
Let (ii) be true, let \(X\) be \(P\)-convex for singular supports, and let \(\sigma_P^0(V^\perp)=0\). If \(V=\RR^n\), then the minimum principle is true. Otherwise \(\sigma_P(V^\perp)=0\), and \(d_X\) satisfies the minimum principle in all \(x+V\) by Theorem~\ref{thm:convex}. So (c) in Theorem~\ref{thm:parameter} is true, and this proves (i). The converse is proved in Section~\ref{ssec:saddle}.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:question}(b)}]
Let \(P(D)\) map \(\cD'(X)\) onto itself. Then \(X\) is \(P\)-convex for supports and for singular supports. Let \(\sigma_P^0(V^\perp)=0\). The cases \(V=\RR^n\) and \(\sigma_P(V^\perp)=0\) are as before. Otherwise \(V^\perp\) is contained in a vector space \(W\) on which \(P\) is degenerate. Since \(X\) is \(P\)-convex for supports, \(P(D)\) maps \(C^\infty(X)\) onto itself \cite[Corollary~10.6.8]{HorII}. By Theorem~\ref{thm:degenerate} the minimum principle is true in all \(x+W^\perp\), and hence also in all \(x+V\), because \(W^\perp\subseteq V\). So (c) in Theorem~\ref{thm:parameter} is true.
\end{proof}

\subsection{The set under a saddle}\label{ssec:saddle}

Let \(W\) be a vector space with \(\sigma_P^0(W)=0\) and \(\sigma_P(W)\ne0\). Since \(\sigma_P^0(\RR^n)=1\), we have \(V=W^\perp\ne\{0\}\). We also have \(W\ne\{0\}\) in the situation of Theorem~\ref{thm:question}(c), and if (ii) in Proposition~\ref{prop:compare} is false, then we can choose \(W\ne\{0\}\). Let \(N\in W\) be a unit vector. We write the points of \(\RR^n\) in the form
\[
x=v+y+zN,\qquad v\in V,\quad y\in W\cap N^\perp,\quad z\in\RR ,
\]
and for \(M\ge1\) and \(\varrho>0\) we consider the set
\begin{equation}\label{e:saddle}
X=\{x:|x|<\varrho,\ z<|v|^2-M|y|^2\} .
\end{equation}

\emph{Step 1. \(P(D)\) does not map \(\cD'(X\times\RR)\) onto itself.} For \(0<s<\varrho/2\) let \(K_s\) be the set of all \(v-sN\) with \(v\in V\) and \(|v|\le\frac\varrho2\). It is a compact subset of \(X\). Since \(0\notin X\), we have \(d_X(-sN)\le s\). The points \(v\) with \(|v|=\frac\varrho2\) form a compact subset of \(X\). So \(d_X(v)\ge\delta\) there with some \(\delta>0\), and \(d_X\ge\delta-s\) on \(\partial K_s\). For \(s<\delta/2\) the minimum of \(d_X\) on \(K_s\) is not taken on \(\partial K_s\). Since \(\sigma_P^0(V^\perp)=0\), (c) in Theorem~\ref{thm:parameter} is false.

\emph{Step 2. If \(M\) is large and \(\varrho\) is small, then \(X\) is \(P\)-convex for singular supports.} Let \(\mathcal V\) be the set of all vector spaces \(V_1\) with \(\sigma_P(V_1^\perp)=0\). If \(V_1\in\mathcal V\) were contained in \(V\), then it would follow that \(\sigma_P(W)\le\sigma_P(V_1^\perp)=0\). So the number
\[
a(V_1)=\max\{|y_1+z_1N|:v_1+y_1+z_1N\in V_1,\ |v_1+y_1+z_1N|=1\}
\]
is positive for all \(V_1\in\mathcal V\). For each dimension \(\sigma_P\) is a continuous function on the compact manifold of the vector spaces of this dimension \cite[(11.3.3)\('\)]{HorII}. So \(\mathcal V\) is compact, and there is an \(a_0\in(0,1]\) with \(a(V_1)\ge a_0\) for all \(V_1\in\mathcal V\). Let
\[
M>\frac4{a_0^2},\qquad(2+2M)\,\varrho<\frac{a_0}2 .
\]
For \(V_1\in\mathcal V\) we choose a unit vector \(c=v_1+y_1+z_1N\in V_1\) with \(|y_1|^2+z_1^2\ge a_0^2\). We show that every line \(x+\RR c\) meets \(X\) in an open interval or not at all. Let
\[
F(r)=|v+rv_1|^2-M|y+ry_1|^2-z-rz_1 .
\]
If \(|y_1|\ge\frac{a_0}2\), then \(F''=2|v_1|^2-2M|y_1|^2<0\), and \(\{F>0\}\) is an interval. If \(|y_1|<\frac{a_0}2\), then \(|z_1|>\frac{a_0}2\), and for \(|x+rc|<\varrho\) we have \(|F'(r)+z_1|\le(2+2M)\varrho<|z_1|\). So \(F\) is strictly monotone on the interval of all \(r\) with \(|x+rc|<\varrho\). In both cases \(x+rc\in X\) for the \(r\) in the intersection of two intervals.

If \(x'\) and \(x''\) are points of \(X\) with \(x''-x'\in\RR c\), then we get \(d_X\ge\min(d_X(x'),d_X(x''))\) on the segment from \(x'\) to \(x''\). For if \(\delta\) is the right side and \(|w|<\delta\), then \(x'+w\) and \(x''+w\) belong to \(X\), and so does the segment between them. Therefore \(d_X\) satisfies the minimum principle in all lines \(x+\RR c\), and hence also in all \(x+V_1\). By Theorem~\ref{thm:convex} the set \(X\) is \(P\)-convex for singular supports.

Steps 1 and 2 show that (i) in Proposition~\ref{prop:compare} is false if (ii) is false.

\emph{Step 3. If \(P_m(N)\ne0\) and \(\varrho\) is small, then \(X\) is \(P\)-convex for supports.} Let \(g(v,y)=|v|^2-M|y|^2\) for \(|v+y|\le\varrho\), and let \(g(v,y)=g(\varrho(v+y)/|v+y|)\) at all other points of \(N^\perp\). There is a number \(L\) that depends only on \(M\) such that this function satisfies the Lipschitz condition with the constant \(\eta=L\varrho\). Let \(X'\) be the set of all \(v+y+zN\) with \(z<g(v,y)\), and let \(C\) be the closed convex cone of all \(v+y+zN\) with \(z\ge\eta|v+y|\). Then \(b+C\) does not meet \(X'\) if \(b\notin X'\). The interior of the dual cone of \(C\) is the set \(\Gamma\) of all \(\nu'+rN\) with \(\nu'\in N^\perp\), \(r\in\RR\) and \(|\nu'|<\eta r\). If \(\varrho\) is small, then \(P_m\ne0\) on \(\Gamma\), because \(P_m(N)\ne0\). By \cite[Theorem~11(i)]{Kal12b} the set \(X'\) is \(P\)-convex for supports. The ball with the radius \(\varrho\) is convex, and so it is also \(P\)-convex for supports. By the definition the intersection of two sets that are \(P\)-convex for supports has the same property, and \(X\) is the intersection of \(X'\) and the ball.

If \(P_m(N)\ne0\), then it follows from Steps 2 and 3 that \(P(D)\) maps \(\cD'(X)\) onto itself. Together with Step 1 this proves Theorem~\ref{thm:question}(c).\qed

\section{The principal part}\label{sec:principal}

In this section we write \(q=P_m\).

\begin{theorem}\label{thm:principal}
If \(P(D)\) maps \(\cD'(X\times\RR)\) onto itself, then so does \(P_m(D)\).
\end{theorem}

\begin{proof}
For \(\lambda\to\infty\) the polynomials \(\lambda^{-m}P(\lambda\xi)\) converge to \(q(\xi)\). So for \(\xi\in\RR^n\), \(t>0\) and every vector space \(W\)
\[
\lim_{\lambda\to\infty}\frac{\tilde P_W(\lambda\xi,\lambda t)}{\tilde P(\lambda\xi,\lambda t)}=\frac{\tilde q_W(\xi,t)}{\tilde q(\xi,t)} .
\]
Therefore \(\sigma_P^0(W)\le\sigma_q^0(W)\). This is \cite[Lemma~6.1]{Hor72}, see \cite[Lemma~3]{Kal12}. So if (c) in Theorem~\ref{thm:parameter} is true for \(P\), then it is true for \(P_m\).
\end{proof}

\begin{lemma}\label{lem:strong}
If \(P\) and \(P_m\) are equally strong, then \(\sigma_P(W)=0\) for all vector spaces \(W\ne\{0\}\) with \(\sigma_P^0(W)=0\).
\end{lemma}

This is a theorem of Kalmes \cite[Theorem~3.10]{KalH}. For operators of principal type it is contained in \cite[Theorem~6.9]{Hor72}, and for homogeneous operators see \cite[Proposition~2.2(iv)]{Yam75} and \cite[Lemma~5]{Kal12b}. The proof is short.

\begin{proof}
Let \(W\ne\{0\}\) and \(\sigma_P^0(W)=0\). The polynomials \(P^+\) and \(q^+\) on \(\RR^n\times\RR\) are equally strong. So by Lemma~\ref{lem:augmented} and \cite[Theorem~11.3.14]{HorII} we get successively \(\sigma_{P^+}(W\times\RR)=0\), \(\sigma_{q^+}(W\times\RR)=0\) and \(\sigma_q^0(W)=0\).

Since \(q\) is homogeneous, \(\tilde q_W(\xi,t)/\tilde q(\xi,t)\) depends only on \(\xi/t\). So there are \(x_j\in\RR^n\) with \(\tilde q_W(x_j,1)/\tilde q(x_j,1)\to0\), and we may assume that \(|x_j|\to\infty\) or that \(x_j\to x_0\). If \(|x_j|\to\infty\), then by \eqref{e:growth} the quotient \(\tilde q_W(x_j,t)/\tilde q(x_j,t)\) also tends to \(0\) for every \(t>1\), and so \(\sigma_q(W)=0\). If \(x_j\to x_0\), then \(q=0\) on \(x_0+W\). We choose a point \(x_1\ne0\) in \(x_0+W\). For all \(s>0\) we have \(q=0\) on \(s(x_0+W)=sx_1+W\), and \(s\to\infty\) gives \(\sigma_q(W)=0\) again. Finally, \(\sigma_q(W)=0\) implies \(\sigma_P(W)=0\) by \cite[Theorem~11.3.14]{HorII}.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:question}(a)}]
If \(P(D)\) maps \(\cD'(X)\) onto itself, then \(X\) is \(P\)-convex for singular supports. Conversely let \(X\) have this property. By Lemma~\ref{lem:strong} and Proposition~\ref{prop:compare} \(P(D)\) maps \(\cD'(X\times\RR)\) onto itself, and hence also \(\cD'(X)\).
\end{proof}

\section{Examples with a parameter}\label{sec:pexamples}

\begin{example}[Schr\"odinger's operator]\label{ex:schroedinger}
Let \(P(\tau,\xi)=\tau+|\xi|^2\) on \(\RR\times\RR^{n-1}\), \(n\ge2\). We show that (ii) in Proposition~\ref{prop:compare} is true, although \(P_m(\tau,\xi)=|\xi|^2\) is not as strong as \(P\). Let \(V\subseteq\RR^n\) be a vector space. If \(V\) contains no vector \((0,e)\) with \(e\ne0\), then the projection of \(V^\perp\) to the space of the variables \(\xi\) is surjective. So there is a \(c\in(0,1]\) such that for every \(\xi\) there is a vector \((a,\eta)\in V^\perp\) of norm at most \(1\) with \(|\eta|=c\) and \(\langle\xi,\eta\rangle=c|\xi|\). The coefficients of the polynomial \(P(\tau+sa,\xi+s\eta)\) in \(s\) are \(P(\tau,\xi)\), \(a+2c|\xi|\) and \(c^2\). For \(t\ge1\) its maximum for \(|s|\le t\) is therefore at least
\[
c'\bigl(|P(\tau,\xi)|+t|\xi|+t^2\bigr)\ge c''\,\tilde P((\tau,\xi),t)
\]
with positive numbers \(c'\) and \(c''\) that do not depend on \((\tau,\xi)\) and \(t\), and so \(\sigma_P^0(V^\perp)>0\). If \(V\) contains a vector \((0,e)\) with \(|e|=1\), then for \(\xi=re\), \(\tau=-r^2\) and \((a,\eta)\in V^\perp\) we have \(P(\tau+a,\xi+\eta)=a+|\eta|^2\). For fixed \(t\) this is bounded, but \(\tilde P((\tau,\xi),t)\ge2rt\to\infty\) for \(r\to\infty\), and so \(\sigma_P(V^\perp)=0\). This proves (ii). So \(P(D)\) maps \(\cD'(X\times\RR)\) onto itself if \(X\) is \(P\)-convex for singular supports.

The converse of Theorem~\ref{thm:principal} is false for this operator. Let \(n\ge3\), and let \(Y\subset\RR^{n-1}\) be open and connected, but not convex. For the elliptic operator \(\Delta\) on \(Y\) and the parameter space \(\RR^2\), Theorems~\ref{thm:question}(a) and~\ref{thm:parameter} show that \(P_m(D)\) maps \(\cD'(\RR\times Y\times\RR)\) onto itself. But for \(X=\RR\times Y\) we have \(d_X(t,x)=d_Y(x)\). If \(P(D)\) mapped \(\cD'(X)\) onto itself, then \(d_Y\) would satisfy the minimum principle in all lines, and \(Y\) would be convex \cite[Corollary~10.8.11]{HorII}.
\end{example}

\begin{example}\label{ex:box}
Let \(n\ge3\), \(\Box=\partial_1^2-\partial_2^2-\dots-\partial_n^2\) and \(P(D)=\Box^2-\partial_1^3\). With \(Q(\xi)=\xi_1^2-\xi_2^2-\dots-\xi_n^2\) we have \(P(\xi)=Q(\xi)^2+i\xi_1^3\). If \(\xi_1^2\ge\frac14|\xi|^2\), then \(|\xi_1|^3\ge\frac18|\xi|^3\), and otherwise \(Q(\xi)\le-\frac12|\xi|^2\). So there is a \(c>0\) with \(|P(\xi)|\ge c\,(Q(\xi)^2+|\xi|^3)\) for \(|\xi|\ge1\). The first derivatives of \(P\) are bounded by multiples of
\[
|Q||\xi|+|\xi|^2\le|\xi|^{-1/2}\bigl(Q^2+|\xi|^3\bigr)+|\xi|^2 ,
\]
and the derivatives of higher order by a multiple of \(|\xi|^2\) for \(|\xi|\ge1\). So \(P^{(\alpha)}(\xi)/P(\xi)\to0\) for \(|\xi|\to\infty\) and all \(\alpha\ne0\). This means that \(P(D)\) is hypoelliptic \cite[Theorem~11.1.3]{HorII}, and \(\sigma_P(W)=1\) for all \(W\).

Let \(N=(0,\dots,0,1)\) and \(W=\RR N\). For \(\xi=s(1,1,0,\dots,0)\) we have \(Q(\xi+rN)=-r^2\), and \(\tilde Q(\xi,t)\ge Q(\xi+t(1,0,\dots,0))\ge2st\) for \(s,t>0\). So \(\sigma_Q^0(W)=0\). Since \(P_4=Q^2\), it follows that \(\sigma_P^0(W)\le\sigma_{P_4}^0(W)=\sigma_Q^0(W)^2=0\). We have \(P_4(N)=1\). By Theorem~\ref{thm:question}(c) there is an open set \(X\) for which the answer to \eqref{e:question} is no. We can take
\[
X=\Bigl\{x\in\RR^n:|x|<\tfrac12,\ x_n<x_1^2+\dots+x_{n-1}^2\Bigr\} .
\]
For Step 1 in the proof is true for every \(\varrho\), Step 2 is not necessary, because all open sets are \(P\)-convex for singular supports if \(P(D)\) is hypoelliptic, and in Step 3 we have \(\eta=1\) and \(Q(\nu)<0\) for all \(\nu\) with \(\nu_1^2+\dots+\nu_{n-1}^2<\nu_n^2\).

The first example of this kind is due to Kalmes \cite{Kal12}. There \(X\) is the complement of a cone, and the principal part of the hypoelliptic operator is the fourth power of a homogeneous polynomial of real principal type, for example of \(Q\). Such polynomials occur already in \cite[Example~6.4]{Hor72}, and Yamada considered \((D_1^2-D_2^2-D_3^2)^4+D_1^6\) as an operator in \(\RR^4\) \cite[p.~252]{Yam75}.
\end{example}

\begin{example}\label{ex:flat}
We use that there is a \(c>0\) with \(\max|gh|\ge c\max|g|\max|h|\) on \([-t,t]\) for all \(t>0\) and all polynomials \(g\) and \(h\) in one variable of degree at most \(8\).

(a) Let \(P(\xi)=\xi_1^6+\xi_1^4|\xi'|^2+|\xi'|^4\) with \(\xi'=(\xi_2,\xi_3)\). This operator in \(\RR^3\) is hypoelliptic, but not semielliptic. Its principal part is \(0\) on the plane \(\xi_1=0\), and \eqref{e:degenerate} is true with \(\mu=4\) there. If \(N\) is a unit vector with \(N_1\ne0\), then the maximum of \(|\xi_1+sN_1|\) for \(|s|\le t\) is at least \(c\,(|\xi_1|+t)\). All terms of \(P\) are \(\ge0\). So for \(t\ge1\), with \(A=|\xi_1|+t\) and other constants,
\[
\tilde P_{\RR N}(\xi,t)\ge c\,(A^6+A^4|\xi'|^2+|\xi'|^4)\ge c'\,\tilde P(\xi,t) ,
\]
because \(A^4t^2\le A^6\) and \(t^4\le A^6\). Hence \(\sigma_P^0(\RR N)>0\), and all \(W\) with \(\sigma_P^0(W)=0\) are contained in the plane \(\xi_1=0\). By Theorem~\ref{thm:question}(b) the answer to \eqref{e:question} is yes for all \(X\).

(b) Let \(n=3\), \(P(\xi)=\xi_1^4\xi_2^4+(1+|\xi|^2)^3\) and \(X=\{x\in\RR^3:x_3<x_1^2\}\). With \(\Lambda=P(\xi)\) we have \(|\xi_1\xi_2|\le\Lambda^{1/4}\) and \(|\xi|\le\Lambda^{1/6}\), and it follows that all derivatives of \(P\) of positive order are \(O(\Lambda^{11/12})\). So \(P(D)\) is hypoelliptic. As in (a) we get \(\sigma_P^0(\RR N)>0\) if \(N_1N_2\ne0\). So all \(W\) with \(\sigma_P^0(W)=0\) are contained in one of the planes \(\xi_1=0\) and \(\xi_2=0\), and the principal part \(\xi_1^4\xi_2^4\) is \(0\) on \(W\). But \(P\) is not degenerate on the plane \(\xi_1=0\), because \(P_8(N+\eta e)=0\) for \(N=(0,0,1)\), \(e=(1,0,0)\) and all \(\eta\). The answer to \eqref{e:question} is no for \(X\). For the plane \(W\) of all \(\xi\) with \(\xi_1=0\) we have \(\sigma_P^0(W)=0\) \cite[Lemma~5(ii)]{Kal12b}, and as in Section~\ref{sec:question} we see that \(d_X\) does not satisfy the minimum principle in the lines \(x_2=0\), \(x_3=-s\) for small \(s>0\). It remains to prove that \(X\) is \(P\)-convex for supports. Let \(\varphi\in C_c^\infty(X)\) and \(\supp P(-D)\varphi\subseteq K\), and let \(K_1\) be the projection of \(K\) to the plane of the variables \((x_1,x_3)\). This is a compact subset of the set \(X_1\) of all \((x_1,x_3)\) with \(x_3<x_1^2\). For \(\eta\in\RR\) the function
\[
\varphi_\eta(x_1,x_3)=\int\varphi(x)\,e^{-ix_2\eta}\,dx_2
\]
belongs to \(C_c^\infty(X_1)\), and \(P(-D_1,-\eta,-D_3)\varphi_\eta=0\) outside of \(K_1\). This operator in \(\RR^2\) is elliptic of order \(6\). By \cite[Theorem~10.6.3 and Corollary~10.8.2]{HorII} the supports of all functions \(\varphi_\eta\) are contained in the set of all points in the convex hull of \(K_1\) whose distance from \(\RR^2\setminus X_1\) is at least that of \(K_1\). So \((x_1,x_3)\) belongs to this compact subset of \(X_1\) for all \(x\in\supp\varphi\), and \(\supp\varphi\) is contained in the convex hull of \(K\).
\end{example}

\section{Curves of singular points}\label{sec:curves}

\subsection{Curves in closed sets}

\begin{lemma}\label{lem:curves}
Let \(F\) and \(G\) be closed subsets of the open set \(X\). \(F\) continues along \(\Gamma^\circ\) up to \(G\) if and only if the following is true. Let \(x_1\in F\setminus G\), and let \(f\) be a real \(C^1\) function in a neighbourhood of \(x_1\) with \(f(x)\ge f(x_1)\) for all \(x\in F\) in this neighbourhood. Then \(f'(x_1)\notin\Gamma\cup(-\Gamma)\).
\end{lemma}

\begin{proof}
Let \(F\) continue along \(\Gamma^\circ\), and let \(f\) be as in the lemma with \(\nu=f'(x_1)\in\Gamma\). We consider the curve with \(x(0)=x_1\). As in \eqref{e:dualcone} there is a \(c>0\) with \(\langle x(t)-x_1,\nu\rangle\le-c|x(t)-x_1|\) for \(t<0\). So \(f(x(t))<f(x_1)\) for \(t<0\) close to \(0\), a contradiction. If \(\nu\in-\Gamma\), then we take \(t>0\). Now we assume that \(F\) has no such normals, and we construct the curves.

\emph{One step.} Let \(x_1\in F\), let \(B\) be a closed ball with the centre \(x_1\) and the radius \(\varrho\) that is contained in \(X\setminus G\), and let \(0<\delta<\kappa\varrho\). We show that there is a \(z\in F\) with \(x_1-z\in\Gamma^\circ\) and \(\langle x_1-z,N\rangle=\delta\). Suppose that there is no such \(z\). For a finite set \(\Theta\subset\Gamma\), \(\Theta\ne\varnothing\), and \(\eta>0\) let \(K\) be the set of all \(x\) with
\[
\langle x_1-x,N\rangle\le\delta ,\qquad\langle x_1-x,\nu\rangle\ge-\eta\quad(\nu\in\Theta) .
\]
These sets are closed and convex, and they contain \(x_1\). The intersection of all of them is the set of all \(x\in x_1-\Gamma^\circ\) with \(\langle x_1-x,N\rangle\le\delta\). Its points satisfy \(|x-x_1|\le\delta/\kappa<\varrho\). Since \(\partial B\) and \(F\cap B\) are compact, we can choose \(\Theta\) and \(\eta\) such that \(K\cap\partial B=\varnothing\), hence \(K\subset B\), and such that \(\langle x_1-x,N\rangle<\delta\) for all \(x\in F\cap K\). Let \(K'\) be the set of all \(x\in K\) with \(\langle x_1-x,\nu\rangle>-\eta\) for all \(\nu\in\Theta\), and let
\[
f(x)=\sum_{\nu\in\Theta}\frac1{\langle x_1-x,\nu\rangle+\eta}\qquad(x\in K') .
\]
We have \(x_1\in F\cap K'\), and \(f(x)\) tends to \(\infty\) if \(x\) approaches a point of \(K\setminus K'\). So \(f\) takes its minimum on \(F\cap K'\) at a point \(x_*\). This is an interior point of \(K\). The derivative
\[
f'(x_*)=\sum_{\nu\in\Theta}\bigl(\langle x_1-x_*,\nu\rangle+\eta\bigr)^{-2}\,\nu
\]
belongs to \(\Gamma\), and \(x_*\in B\) does not belong to \(G\). This is a contradiction.

\emph{A part of the curve.} Let \(x_1\in F\), and let \(\varrho>0\) be such that the closed ball with the centre \(x_1\) and the radius \(2\varrho\) is contained in \(X\setminus G\). For \(k\ge1\) we make \(2^k\) steps with \(\delta=2^{-k}\kappa\varrho\), where every step begins at the point that we have found in the step before. This is possible, because all these points \(z\) satisfy \(x_1-z\in\Gamma^\circ\) and \(\langle x_1-z,N\rangle\le\kappa\varrho\), and so \(|x_1-z|\le\varrho\). We join them by segments and get a \(\Gamma^\circ\)-curve \(x_k\) on \([-\kappa\varrho,0]\) with \(x_k(0)=x_1\) and \(x_k(-j2^{-k}\kappa\varrho)\in F\) for \(0\le j\le2^k\). By the theorem of Arzel\`a and Ascoli a subsequence converges uniformly to a \(\Gamma^\circ\)-curve \(x\). Since \(F\) is closed in \(X\), we have \(x(-j2^{-k}\kappa\varrho)\in F\) for all \(k\) and \(j\), and by continuity \(x(t)\in F\) for all \(t\).

\emph{The whole curve.} The set \(G\cup\partial X\) is closed. For \(z\in F\setminus G\) let \(\varrho(z)\) be the minimum of \(1\) and a third of the distance from \(z\) to this set. We begin at \(x_0\) and add successively parts of the length \(\kappa\varrho(z)\), where \(z\) is the last point that we have reached. This gives a \(\Gamma^\circ\)-curve \(x:(a,0]\to F\setminus G\). If \(a\) is finite, then the numbers \(\varrho(z)\) tend to \(0\). Since \(x\) is Lipschitz continuous, \(x(t)\) converges for \(t\to a\), and the limit belongs to \(G\cup\partial X\). With \(-\Gamma\) and \(-N\) in place of \(\Gamma\) and \(N\) we get the part of the curve for \(t\ge0\) in the same way.
\end{proof}

For the integral curves of a vector field in place of the \(\Gamma^\circ\)-curves such a lemma is due to Bony \cite[Th\'eor\`eme~2.1]{Bon69}, see \cite[Theorem~8.5.11]{HorI}. For a convex set of directions it belongs to the theory of differential inclusions. There a closed set that contains a solution through each of its points is called weakly invariant, and it is known that this is a condition on the normals of the set, see \cite[Chapter~4]{CLSW98}.

For supports the lemma gives a simple theorem. \emph{Let \(P\) have positive degree and the principal part \(p\). For all \(X\) and all \(u\in\cD'(X)\) the set \(\supp u\) continues along \(\Gamma^\circ\) up to \(\supp P(D)u\) if and only if \(p(\nu)\ne0\) for all \(\nu\in\Gamma\).} For by Holmgren's theorem \cite[Theorem~8.6.5]{HorI} the normals \(\nu\) of \(\supp u\) at the points outside of \(\supp P(D)u\) satisfy \(p(\nu)=0\). And if \(\nu\in\Gamma\) and \(p(\nu)=0\), then there is a solution \(u\) of \(P(D)u=0\) in \(\RR^n\) whose support is the half-space \(\langle x,\nu\rangle\ge0\) \cite[Theorem~8.6.7]{HorI}, and this set does not continue along \(\Gamma^\circ\).

\subsection{The normals of the set of the singularities}

We need two facts on carriers in the direction \(\theta\). Let \(m\) be the degree of \(P\). For \(|w|\le t\) the first derivatives of \(P\) at \(\eta+w\) are at most \(C\tilde P(\eta,t)/t\), where \(C\) depends only on \(m\) and \(n\). So \(|\tilde P_W(\eta,t)-\tilde P_{W'}(\eta,t)|\le C\,d(W,W')\tilde P(\eta,t)\) with the Hausdorff distance \(d\) of the unit balls of \(W\) and \(W'\). It follows that a limit of carriers in the direction \(\theta\) is a carrier in the direction \(\theta\). By \eqref{e:carrier} a vector space that contains a carrier in the direction \(\theta\) is also one.

\begin{lemma}\label{lem:normals}
Let \(X\subseteq\RR^n\) be open, \(u\in\cD'(X)\) and \(\WF_\theta(P(D)u)=\varnothing\). Let \(x_1\in\WF_\theta(u)\), and let \(f\) be a real \(C^1\) function in a neighbourhood of \(x_1\) with \(f(x)\ge f(x_1)\) for all \(x\in\WF_\theta(u)\) in this neighbourhood. If \(\nu=f'(x_1)\ne0\), then \(\nu^\perp\) is a carrier of \(P\) in the direction \(\theta\).
\end{lemma}

\begin{proof}
Suppose that \(\nu^\perp\) is not a carrier in the direction \(\theta\). Then no carrier \(V\) in this direction is contained in \(\nu^\perp\). The set of these carriers is closed. So there is a \(c>0\) such that every one of them contains a unit vector \(v\) with \(\langle v,\nu\rangle\ge c\). Let \(F=\WF_\theta(u)\), \(x_1=0\) and \(f(0)=0\), let \(0<\eps<\frac c2\), and let \(q(x)=\langle x,\nu\rangle+\eps|x|\). Since \(f\ge0\) on \(F\) near \(0\) and \(f(x)=\langle x,\nu\rangle+o(|x|)\), there is an \(R>0\) such that the closed ball \(|x|\le R\) is contained in \(X\) and
\begin{equation}\label{e:barrier}
q(x)\ge\frac\eps2\,|x|\qquad(x\in F,\ |x|\le R) .
\end{equation}
Let \(h>0\), and let \(U\) be the set of all \(x\) with \(|x|<R\) and \(q(x)<h\). It contains the point \(0\in F\). By Theorem~\ref{thm:smallest} for the open set \(U\) there are an \(x\in U\) and a carrier \(V\) in the direction \(\theta\) such that a connected component \(Y\) of \((x+V)\cap U\) is contained in \(F\). Let \(v\in V\) be a unit vector with \(\langle v,\nu\rangle\ge c\), and let \(y\in Y\). By \eqref{e:barrier} \(|y|\le2h/\eps\). For \(0\le r\le3h/c\) we have \(q(y-rv)\le q(y)-cr+\eps r\le q(y)-\frac c2r<h\) and \(|y-rv|\le2h/\eps+3h/c\). If \(h\) is small, then this is less than \(R\). So all these points belong to \(U\), hence to \(Y\) and to \(F\). But for \(r=3h/c\) we get \(q(y-rv)<h-\frac32h<0\), and this contradicts \eqref{e:barrier}.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:curves}}]
Let (a) be true, \(F=\WF_\theta(u)\) and \(G=\WF_\theta(P(D)u)\). If \(x_1\) and \(f\) are as in Lemma~\ref{lem:curves} and \(\nu=f'(x_1)\ne0\), then \(\nu^\perp\) is a carrier in the direction \(\theta\) by Lemma~\ref{lem:normals} for the open set \(X\setminus G\). So \(\nu\notin\Gamma\cup(-\Gamma)\), and (b) follows from Lemma~\ref{lem:curves}.

Now let \(\nu\in\Gamma\), and let \(\nu^\perp\) be a carrier in the direction \(\theta\). We show that there is a continuous solution \(u\) of \(P(D)u=0\) in \(\RR^n\) with
\begin{equation}\label{e:hyperplanesolution}
\varnothing\ne\WF_\theta(u)\subseteq\nu^\perp .
\end{equation}
Then (b) is false. For \(\langle x,\nu\rangle\) is constant on \(\nu^\perp\), and on a \(\Gamma^\circ\)-curve we have \(\langle x(t)-x(s),\nu\rangle>0\) for \(s<t\). So \(\nu^\perp\) does not contain a \(\Gamma^\circ\)-curve.

We use the solutions that H\"ormander constructed in the proof of \cite[Theorem~11.3.1]{HorII}, and we choose their frequencies close to the direction \(\theta\). For a given \(\delta>0\) the proof of \cite[Lemma~11.3.4]{HorII} remains valid if we use \eqref{e:carrier} and consider only points \(\eta\) with \(|\eta/|\eta|-\theta|<\delta\). So we get the following from \cite[(11.3.14) to (11.3.18)]{HorII} for every integer \(l\ge1\). There are a point \(\eta_l\in\RR^n\) with \(|\eta_l/|\eta_l|-\theta|<1/l\), where \(|\eta_l|\) can be larger than any given number, and a function \(v_l\in C^\infty(\RR^n)\) with \(v_l(0)=1\), such that \(u_l(x)=e^{i\langle x,\eta_l\rangle}v_l(x)\) satisfies \(P(D)u_l=0\) and
\begin{align*}
|D^\alpha v_l(x)|&\le|\eta_l|^{3/4}&&\text{for }|x|\le l,\ |\alpha|\le l,\\
|D^\alpha u_l(x)|&\le1&&\text{for }|x|\le l,\ |\langle x,\nu\rangle|\ge1/l,\ |\alpha|\le l .
\end{align*}
Here every derivative of \(v_l\) brings only a factor \(O(\log|\eta_l|)\), because \(v_l\) is a mean value of exponential functions whose frequencies are of this size, see \cite[(11.3.15)]{HorII}. Let \(u=\sum_l|\eta_l|^{-1}u_l\). If the numbers \(|\eta_l|\) increase fast enough, then the sum converges locally uniformly in \(\RR^n\), and in the set \(\langle x,\nu\rangle\ne0\) this is also true for all derivatives. So \(P(D)u=0\) and \(\WF_\theta(u)\subseteq\nu^\perp\).

Suppose that \((0,\theta)\notin\WF(u)\). Then there are a \(\varphi\in C_c^\infty(\RR^n)\) with \(\varphi(0)=1\) and a \(c\in(0,\frac12)\) such that the Fourier transform of \(\varphi u\) at \(\zeta\) is \(O(|\zeta|^{-M})\) for all \(M\) if \(|\zeta/|\zeta|-\theta|<3c\). By the bounds for \(v_l\) the Fourier transform of \(\varphi u_l\) is at most \(C_M(1+|\zeta-\eta_l|)^{-M}|\eta_l|^{3/4}\) for large \(l\), where \(C_M\) does not depend on \(l\). So if the numbers \(|\eta_l|\) increase fast enough, then in the ball \(|\zeta-\eta_l|\le c|\eta_l|\) the other terms of the sum contribute only \(O(|\eta_l|^{-M})\) to the Fourier transform of \(\varphi u\). Hence the Fourier transform of \(\varphi u_l\) is \(O(|\eta_l|^{-M})\) in this ball for all \(M\), and its integral over the complement of the ball is also \(O(|\eta_l|^{-M})\). By Fourier's inversion formula \(1=\varphi(0)u_l(0)\to0\) for \(l\to\infty\), a contradiction.

For the singular supports we use \cite[Theorem~11.3.6]{HorII} with \(k=1\) in place of Lemma~\ref{lem:normals}. It says that \(\nu^\perp\) is a carrier in some direction if \(x_1\) and \(f\) are as in Lemma~\ref{lem:curves} for \(F=\ssupp u\), \(G=\ssupp P(D)u\) and \(\nu=f'(x_1)\ne0\). Conversely, if \(\nu\in\Gamma\) and \(\nu^\perp\) is a carrier in some direction, then \(\nu^\perp\) is the singular support of a solution of \(P(D)u=0\) in \(\RR^n\) \cite[Theorem~11.3.1]{HorII}. So the last statement of the theorem follows in the same way.
\end{proof}

The curves in Theorem~\ref{thm:curves}(b) can always be chosen such that \(\langle x,\theta\rangle\) is constant on them. For if (a) is true for \(\Gamma\) and if there is any carrier in the direction \(\theta\), then by Lemma~\ref{lem:orthogonal} (a) is also true for the cone \(\Gamma+\RR\theta\), which does not contain \(0\) and has the dual cone \(\Gamma^\circ\cap\theta^\perp\). (If there is no carrier in this direction, then \(\WF_\theta(u)=\WF_\theta(P(D)u)\).)

\subsection{Hyperbolic operators}\label{sec:hyperbolic}

Let \(P\) be hyperbolic with respect to \(N\) in the sense of G\aa rding, let \(m\) be its degree and \(p\) its principal part. Let \(p_\theta\) be the homogeneous part of lowest degree of the polynomial \(\eta\mapsto p(\theta+\eta)\). It is hyperbolic with respect to \(N\), and the component \(\Gamma(p_\theta,N)\) of the set of all \(\nu\) with \(p_\theta(\nu)\ne0\) that contains \(N\) is an open convex cone \cite[Lemmas 8.7.2 and~8.7.3]{HorI}. The dual cone \(C_\theta=\Gamma(p_\theta,N)^\circ\) is the \emph{local propagation cone} \cite[p.~112]{ABG70}. It contains the singularities with the frequency~\(\theta\) of the fundamental solution with support in the half-space \(\langle x,N\rangle\ge0\) \cite[Theorem~12.6.2]{HorII}.

\begin{theorem}\label{thm:hyperbolic}
Let \(P\) be hyperbolic with respect to \(N\), \(p(\theta)=0\) and \(N\in\Gamma\). The statements in Theorem~\textup{\ref{thm:curves}} are true if and only if \(\Gamma\subseteq\Gamma(p_\theta,N)\). In particular, for all \(u\in\cD'(X)\) the set \(\WF_\theta(u)\) continues along \(C_\theta\) up to \(\WF_\theta(P(D)u)\), and here one cannot take a smaller cone \(\Gamma^\circ\) in place of \(C_\theta\).
\end{theorem}

For the Cauchy problem this means that a singularity of the data can split, turn and change its velocity, but it cannot disappear. For \(\zeta\ne0\) let \(C_\zeta=C_{\zeta/|\zeta|}\).

\begin{corollary}\label{cor:cauchy}
Let \(x=(t,y)\in\RR\times\RR^{n-1}\) and \(N=(1,0)\), and let \(P\) be hyperbolic with respect to \(N\). Let \(u\) be a smooth function of \(t\in\RR\) with values in \(\cD'(\RR^{n-1})\) and \(P(D)u=0\), and let \((y_0,\eta)\) belong to the wave front set of \(\partial_t^ku(0,\,\cdot\,)\) for some \(k\ge0\). There are a real zero \(\tau\) of \(p(\,\cdot\,,\eta)\) and a Lipschitz continuous function \(y:\RR\to\RR^{n-1}\) with \(y(0)=y_0\) such that \((t,y(t);\tau,\eta)\in\WF(u)\) for all \(t\), and \((t-s,y(t)-y(s))\in C_{(\tau,\eta)}\) for \(s<t\).
\end{corollary}

\begin{proof}
Suppose that \((0,y_0;\tau,\eta)\notin\WF(u)\) for all \(\tau\in\RR\). Since \(P(D)u=0\) and \(p(N)\ne0\), \(\WF(u)\) does not contain \((0,y_0;\pm1,0)\) either. So the restriction of \(\partial_t^ku\) to the plane \(t=0\) does not have \((y_0,\eta)\) in its wave front set \cite[Theorem~8.2.4]{HorI}. This is a contradiction. Hence \((0,y_0;\zeta)\in\WF(u)\) for some \(\zeta=(\tau,\eta)\), and \(p(\zeta)=0\). We use Theorem~\ref{thm:hyperbolic} with \(X=\RR^n\). Here \(a=-\infty\) and \(b=\infty\). Since \(\langle x(t)-x(s),N\rangle=t-s\), the parameter of the curve through \((0,y_0)\) is the time.
\end{proof}

The following estimate is close to \cite[Lemmas 3.3 to~3.5]{Wak78} and \cite[Lemma~12.6.3]{HorII}.

\begin{lemma}\label{lem:conic}
Let \(p(\theta)=0\) and \(\nu\in\Gamma(p_\theta,N)\). There are an open cone \(\Omega\) with \(\theta\in\Omega\) and positive numbers \(\eps\), \(B\) and \(c\) with
\begin{equation}\label{e:conic}
|P(\eta-i\tau\nu)|\ge c\,\tilde P(\eta,\tau)\qquad(\eta\in\Omega,\ B\le\tau\le\eps|\eta|) .
\end{equation}
\end{lemma}

\begin{proof}
There is an \(r>0\) such that the closed ball \(K_1\) with the centre \(\nu\) and the radius \(r\) is contained in \(\Gamma(p_\theta,N)\). By \cite[Lemma~8.7.4]{HorI} there are a neighbourhood \(U\) of \(\theta\) and an \(\eps_1>0\) with \(p(\eta+it\nu_1)\ne0\) for \(\eta\in U\), \(\nu_1\in K_1\) and \(0<|t|<\eps_1\). Both signs of \(t\) are possible here, because the coefficients of \(p/p(N)\) are real. Let \(\eta\) belong to a small neighbourhood \(U'\) of \(\theta\), let \(|t|>0\) be small, and let \(w=w_1+iw_2\in\mathbb C^n\) with \(|w|\le r\). Then
\[
p\bigl(\eta+it(\nu+w)\bigr)=p\bigl((\eta-tw_2)+it(\nu+w_1)\bigr)\ne0 .
\]
So the polynomial \(z\mapsto p(\eta+it\nu+zitw)\) has no zeros with \(|z|\le1\). Its degree is at most \(m\), and therefore \(|p(\eta+it\nu+itw)|\le2^m|p(\eta+it\nu)|\). By Cauchy's inequalities and Taylor's formula it follows that
\begin{equation}\label{e:weight}
\tilde p(\eta,|t|)\le C\,|p(\eta+it\nu)| .
\end{equation}
Since \(p\) is homogeneous, this is true for all \(\eta\) in the cone \(\Omega\) that is generated by \(U'\) and for \(0<|t|\le\eps|\eta|\), if \(\eps\) is small.

Let \(P_j\) be the homogeneous part of \(P\) of degree \(j<m\). It is weaker than \(p\) \cite[Theorem~12.4.6]{HorII}, that is, \(\tilde P_j(\eta,1)\le C\tilde p(\eta,1)\). So \(\tilde P_j(\eta,\tau)=\tau^j\tilde P_j(\eta/\tau,1)\le C\tau^{j-m}\tilde p(\eta,\tau)\) for \(\tau>0\). For \(\eta\in\Omega\) and \(1\le\tau\le\eps|\eta|\) it follows from Taylor's formula and \eqref{e:weight} that
\[
|(P-p)(\eta-i\tau\nu)|\le C\sum_{j<m}\tilde P_j(\eta,\tau)\le C'\tau^{-1}\,\tilde p(\eta,\tau)\le C''\tau^{-1}\,|p(\eta-i\tau\nu)|
\]
and \(\tilde P(\eta,\tau)\le C\tilde p(\eta,\tau)\). For \(\tau\ge2C''\) we get \(|P(\eta-i\tau\nu)|\ge\frac12|p(\eta-i\tau\nu)|\ge c\,\tilde P(\eta,\tau)\).
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:hyperbolic}}]
Let \(\nu\in\Gamma(p_\theta,N)\) be a unit vector and \(W=\RR\nu\). All norms on the space of polynomials of degree at most \(m\) in one variable are equivalent. So the left side of \eqref{e:conic} is at most a multiple of \(\tilde P_W(\eta,\tau)\). Hence for \(V=\nu^\perp\) the quotient in \eqref{e:carrier} has a positive lower bound for \(\eta\) near the direction \(\theta\) and \(B\le t\le\eps|\eta|\). For \(1<t<B\) this is also true, because \(\tilde P_W(\eta,B)\le CB^m\tilde P_W(\eta,t)\) and \(\tilde P(\eta,t)\le\tilde P(\eta,B)\). So \(\nu^\perp\) is not a carrier in the direction \(\theta\), and the statements in Theorem~\ref{thm:curves} are true for all \(\Gamma\subseteq\Gamma(p_\theta,N)\).

Conversely let (b) of Theorem~\ref{thm:curves} be true, and let \(E\) be the fundamental solution of \(P(D)\) with support in the half-space \(\langle x,N\rangle\ge0\). We take \(u=E\) and \(X=\RR^n\). Then \(\WF_\theta(P(D)u)=\{0\}\). Let \(x_0\in\WF_\theta(E)\) and \(x_0\ne0\). Since \(\langle x,N\rangle\ge0\) on \(\supp E\), the number \(a\) for the curve through \(x_0\) is finite, and \(x(t)\to0\) for \(t\to a\). So \(x_0\in\Gamma^\circ\). By \cite[Theorem~12.6.1]{HorII} \(C_\theta\) is contained in the closed convex cone that is generated by \(\WF_\theta(E)\). Therefore \(C_\theta\subseteq\Gamma^\circ\). It follows that \(\Gamma\) is contained in the closure of \(\Gamma(p_\theta,N)\), and since both cones are open and convex, \(\Gamma\subseteq\Gamma(p_\theta,N)\).
\end{proof}

For the cone \(C_\theta\) there is also a direct proof that does not use carriers. Let \(F=\WF_\theta(u)\) and \(G=\WF_\theta(P(D)u)\), let \(x_1\) and \(f\) be as in Lemma~\ref{lem:curves}, and suppose that \(\nu=f'(x_1)\in\Gamma(p_\theta,N)\). As in \eqref{e:dualcone} there is a \(c>0\) with \(\langle x,\nu\rangle\ge c|x|\) for \(x\in C_\theta\). So for a small \(r>0\) we have \(f(x_1-x)<f(x_1)\), hence \(x_1-x\notin F\), if \(x\in C_\theta\) and \(0<|x|\le r\). Let \(\chi\in C_c^\infty(X\setminus G)\) be \(1\) near \(x_1\) and \(0\) for \(|x-x_1|\ge r\), let \(v=\chi u\), and let \(E\) be the fundamental solution with support in \(\Gamma(p,N)^\circ\), where \(\Gamma(p,N)\) is the component of the set \(p\ne0\) that contains \(N\). Then \(v=E*P(D)v\), and \(\WF_\theta(P(D)v)\) is contained in \(F\cap\supp d\chi\). By \cite[(8.2.16)]{HorI} and \cite[Theorem~12.6.2]{HorII} there is an \(x\in C_\theta\) with \(x_1-x\in F\cap\supp d\chi\). But then \(0<|x|\le r\), a contradiction. If \(\nu\in-\Gamma(p_\theta,N)\), then we use the fundamental solution with support in \(-\Gamma(p,N)^\circ\). So Lemma~\ref{lem:curves} gives the curves. With the Corollary of \cite[Theorem~3.2]{Wak78} in place of the results in \cite{HorII} the same argument applies to operators \(P(x,D)\) whose principal part has constant coefficients and whose terms of lower order have coefficients in \(C^\infty\), if the polynomial \(P(x,\,\cdot\,)\) is hyperbolic with respect to \(N\) for every fixed \(x\).

If \(p\) has a simple zero at \(\theta\), then \(C_\theta\) is a half-line, and the curves are the bicharacteristic lines. If \(p(\theta)\ne0\), then \(\WF_\theta(u)=\WF_\theta(P(D)u)\) \cite[Theorem~8.3.1]{HorI}.

Theorem~\ref{thm:hyperbolic} is also true if \(P\) is hyperbolic only near the direction \(\theta\), as in \cite{And71}. Suppose that \(p(\theta)=0\), that \(p(\eta+itN)\ne0\) if \(\eta\) is close to \(\theta\) and \(t\ne0\) is small, and that \(\tilde P_j(\eta,1)\le C\tilde p(\eta,1)\) for the homogeneous parts \(P_j\), \(j<m\), and for all \(\eta\) in a conic neighbourhood of \(\theta\). Then \(p_\theta\) is hyperbolic with respect to \(N\) \cite[Lemma~8.7.2]{HorI}, and the proof that no \(\nu^\perp\) with \(\nu\in\Gamma(p_\theta,N)\) is a carrier remains valid. For the converse let \(N\in\Gamma\) and \(\Gamma\not\subseteq\Gamma(p_\theta,N)\). Then there is a \(\nu\in\Gamma\) with \(p_\theta(\nu)=0\), because \(\Gamma\) is connected. Let \(\mu\) be the degree of \(p_\theta\). For \(r\to\infty\) the polynomials \(r^{\mu-m}P(r\theta+\,\cdot\,)\) converge to a polynomial \(Q\) with the principal part \(p_\theta\). On the line \(\RR\nu\) the degree of \(Q\) is less than \(\mu\). So for \(V=\nu^\perp\) and \(\eta=r\theta\), \(r\to\infty\), the quotient in \eqref{e:carrier} has a limit, and this is \(O(t^{-1})\) for \(t\to\infty\). Hence \(\nu^\perp\) is a carrier in the direction \(\theta\). The operators in Example~\ref{ex:products} are of this kind.

\subsection{Examples}\label{sec:cexamples}

\begin{example}[Products]\label{ex:products}
Let \(P=P_1\cdots P_k\), where the principal parts \(p_i\) of the \(P_i\) are real. Let \(J\) be the set of all \(i\) with \(p_i(\theta)=0\), and suppose that \(J\ne\varnothing\) and \(v_i=p_i'(\theta)\ne0\) for \(i\in J\). The maximum of the absolute value of a product of polynomials of bounded degree on a ball is equivalent to the product of the maxima. So a sequence for which the quotient in \eqref{e:carrier} for \(P\) tends to \(0\) has a subsequence for which this is so for one of the \(P_i\). It follows that \(\nu^\perp\) is a carrier of \(P\) in the direction \(\theta\) if and only if \(\langle v_i,\nu\rangle=0\) for some \(i\in J\). So for every choice of numbers \(\sigma_i=\pm1\) we can take
\[
\Gamma=\{\nu:\sigma_i\langle v_i,\nu\rangle>0\text{ for all }i\in J\},\qquad\Gamma^\circ=\Bigl\{\sum_{i\in J}c_i\sigma_iv_i:c_i\ge0\Bigr\},
\]
if \(\Gamma\) is not empty. The terms of lower order of the \(P_i\) are arbitrary. For example let \(P_1(\zeta)=\zeta_1^2+\zeta_2^2-\zeta_3^2-\zeta_4^2\), \(P_2(\zeta)=\zeta_1^2+2\zeta_2^2-\zeta_3^2-2\zeta_4^2\) and \(\theta=\frac12(1,1,1,1)\). The operator \(P=P_1P_2\) is not hyperbolic, and \(v_1=(1,1,-1,-1)\), \(v_2=(1,2,-1,-2)\). So every singular point with the frequency \(\theta\) lies on two kinds of curves, one with directions between \(v_1\) and \(v_2\) and one with directions between \(v_1\) and \(-v_2\).
\end{example}

\begin{example}[Singularities that turn]\label{ex:turn}
Let \(P(D)=D_2D_3\) in \(\RR^3\) and \(\theta=e_1\), and let \(u\) be H\"ormander's solution \eqref{e:hormanderexample}. Then \(\WF_\theta(u)\) is the set of all \(x\) with \(x_1=0\) that satisfy
\[
|x_2|\le1,\ x_3\notin(2,3)\qquad\text{or}\qquad|x_2|\ge1,\ 2\le x_3\le3 .
\]
By Example~\ref{ex:products} it continues along the cone of all \(x\) with \(x_1=0\), \(x_2\ge0\) and \(x_3\ge0\). We follow such a curve from \(0\) in the direction of increasing \(x_2\) and \(x_3\). It can leave the set \(|x_2|\le1\), \(x_3\le2\) only at the point \((0,1,2)\), and there it comes to the set \(x_2\ge1\), \(2\le x_3\le3\). No half-line from \(0\) in this direction is contained in \(\WF_\theta(u)\). So we cannot always choose the curves as straight lines.
\end{example}

\begin{example}[The polynomial \(p_\theta\) is not enough if \(P\) is not hyperbolic]\label{ex:notenough}
Let \(P(\zeta)=\zeta_1^2\zeta_3+\zeta_2\zeta_4^2\) in \(\RR^4\) and \(\theta=e_3\). Then \(p_\theta(\zeta)=\zeta_1^2\) is hyperbolic with respect to \(e_1\), and \(\Gamma(p_\theta,e_1)^\circ\) is the half-line that is generated by \(e_1\). But let \(s\in\RR\) and
\[
\eta=(sr^{1/2},\,-s^2r^{1/2},\,r,\,r^{3/4}),\qquad r\to\infty .
\]
Then \(P(\eta)=0\), \(P'(\eta)=(2sr^{3/2},\,r^{3/2},\,s^2r,\,-2s^2r^{5/4})\), and the second derivatives of \(P\) are \(O(r)\) at \(\eta\) and in bounded distance from it. So \(r^{-3/2}P(\eta+\,\cdot\,)\) converges to \(2s\zeta_1+\zeta_2\), and \(\eta/|\eta|\to e_3\). Let \(v=(2s,1,0,0)\). For the space \(v^\perp\) in place of \(V^\perp\) the quotient in \eqref{e:carrier} tends to \(0\) along this sequence for every \(t\). Hence the line \(\RR v\) is a carrier in the direction \(e_3\) for every \(s\in\RR\), and by \cite[Theorem~11.3.1]{HorII} there are solutions whose singular support is this line. For \(s\to\infty\) we see that \(\RR e_1\) is also a carrier. A hyperplane \(\nu^\perp\) contains one of the lines \(\RR v\) if \(\nu_1\ne0\), and it contains \(\RR e_1\) if \(\nu_1=0\). So all hyperplanes are carriers in the direction \(e_3\), and there is no cone \(\Gamma\) as in Theorem~\ref{thm:curves}.
\end{example}


\begin{thebibliography}{99}
\bibitem{And71} K.~G. Andersson, \emph{Propagation of analyticity of solutions of partial differential equations with constant coefficients}, Ark. Mat. 8 (1971), 277--302.
\bibitem{ABG70} M.~F. Atiyah, R.~Bott and L.~G\aa rding, \emph{Lacunas for hyperbolic differential operators with constant coefficients I}, Acta Math. 124 (1970), 109--189.
\bibitem{BoDo06} J.~Bonet and P.~Doma\'nski, \emph{Parameter dependence of solutions of differential equations on spaces of distributions and the splitting of short exact sequences}, J. Funct. Anal. 230 (2006), 329--381.
\bibitem{Bon69} J.-M. Bony, \emph{Principe du maximum, in\'egalit\'e de Harnack et unicit\'e du probl\`eme de Cauchy pour les op\'erateurs elliptiques d\'eg\'en\'er\'es}, Ann. Inst. Fourier 19 (1969), 277--304.
\bibitem{CiKa26} T.~Cia\'s, T.~Kalmes, \emph{From zero solutions with partially bounded supports to solvability and Runge approximation for partial differential equations}, preprint (2026), arXiv:2607.19272.
\bibitem{CLSW98} F.~H. Clarke, Yu.~S. Ledyaev, R.~J. Stern and P.~R. Wolenski, \emph{Nonsmooth analysis and control theory}, Graduate Texts in Mathematics 178, Springer, New York, 1998.
\bibitem{DeKa23} A.~Debrouwere and T.~Kalmes, \emph{Linear topological invariants for kernels of convolution and differential operators}, J. Funct. Anal. 284 (2023), no.~10, 109886, arXiv:2204.11733.
\bibitem{DeKa25} A.~Debrouwere and T.~Kalmes, \emph{Linear topological invariants for kernels of differential operators by shifted fundamental solutions}, Arch. Math. (Basel) 124 (2025), 177--193, arXiv:2301.02617.
\bibitem{FrKa10} L.~Frerick and T.~Kalmes, \emph{Some results on surjectivity of augmented semi-elliptic differential operators}, Math. Ann. 347 (2010), 81--94. (We cite the numbers of the authors' manuscript.)
\bibitem{Gab70} A.~M.~Gabrielov, \emph{On a theorem of H\"ormander}, Funkcional. Anal. i Prilo\v zen. 4 (1970), no.~2, 18--22; English translation: Functional Anal. Appl. 4 (1970), 106--109.
\bibitem{Hor62} L.~H\"ormander, \emph{On the range of convolution operators}, Ann. of Math. 76 (1962), 148--170.
\bibitem{Hor70} L.~H\"ormander, \emph{On the singularities of solutions of partial differential equations}, Comm. Pure Appl. Math. 23 (1970), 329--358.
\bibitem{Hor71} L.~H\"ormander, \emph{On the existence and the regularity of solutions of linear pseudo-differential equations}, Enseign. Math. 17 (1971), 99--163.
\bibitem{Hor72} L.~H\"ormander, \emph{On the singularities of solutions of partial differential equations with constant coefficients}, Israel J. Math. 13 (1972), 82--105.
\bibitem{Hor72S} L.~H\"ormander, \emph{On the singularities of solutions of partial differential equations with constant coefficients}, S\'eminaire Goulaouic-Schwartz 1971--1972, expos\'e no.~25, \'Ecole Polytechnique, Paris, 1972, 1--6.
\bibitem{HorII} L.~H\"ormander, \emph{The analysis of linear partial differential operators II}, Springer, Berlin, 1983.
\bibitem{HorI} L.~H\"ormander, \emph{The analysis of linear partial differential operators I}, 2nd ed., Springer, Berlin, 1990.
\bibitem{Hor00} L.~H\"ormander, \emph{Local \(P\)-convexity}, J. Anal. Math. 80 (2000), 101--141.
\bibitem{KaWa89} K.~Kajitani and S.~Wakabayashi, \emph{Microhyperbolic operators in Gevrey classes}, Publ. Res. Inst. Math. Sci. 25 (1989), 169--221.
\bibitem{KaWa91} K.~Kajitani and S.~Wakabayashi, \emph{Propagation of singularities for several classes of pseudodifferential operators}, Bull. Sci. Math. 115 (1991), 397--449.
\bibitem{KaWa94b} K.~Kajitani and S.~Wakabayashi, \emph{Microlocal a priori estimates and the Cauchy problem II}, Japan. J. Math. (N.S.) 20 (1994), 1--71.
\bibitem{Kal11} T.~Kalmes, \emph{Every \(P\)-convex subset of \(\RR^2\) is already strongly \(P\)-convex}, Math. Z. 269 (2011), 721--731, arXiv:0907.3037.
\bibitem{Kal12} T.~Kalmes, \emph{The augmented operator of a surjective partial differential operator with constant coefficients need not be surjective}, Bull. Lond. Math. Soc. 44 (2012), 610--614, arXiv:1105.4805.
\bibitem{KalH} T.~Kalmes, \emph{Surjectivity of augmented linear partial differential operators with constant coefficients and a conjecture of Tr\`eves}, Habilitationsschrift, Universit\"at Trier, 2012, urn:nbn:de:hbz:385-8760.
\bibitem{Kal12b} T.~Kalmes, \emph{Some results on surjectivity of augmented differential operators}, J. Math. Anal. Appl. 386 (2012), 125--134.
\bibitem{Kal19} T.~Kalmes, \emph{Surjectivity of differential operators and linear topological invariants for spaces of zero solutions}, Rev. Mat. Complut. 32 (2019), 37--55, arXiv:1408.4356.
\bibitem{Lie83} O.~Liess, \emph{Necessary and sufficient conditions for propagation of singularities for systems of linear partial differential operators with constant coefficients}, Comm. Partial Differential Equations 8 (1983), 89--198.
\bibitem{Lie88} O.~Liess, \emph{Localization and propagation of analytic singularities for operators with constant coefficients}, Comm. Partial Differential Equations 13 (1988), 729--767.
\bibitem{Mal56} B.~Malgrange, \emph{Existence et approximation des solutions des \'equations aux d\'eriv\'ees partielles et des \'equations de convolution}, Ann. Inst. Fourier 6 (1956), 271--355.
\bibitem{Ney65} M.~Neymark, \emph{On the existence of solutions of differential equations with constant coefficients}, Ark. Mat. 5 (1965), 433--443.
\bibitem{Per72} J.~Persson, \emph{On the extreme singular supports of solutions of linear partial differential equations with constant coefficients}, Matematiche (Catania) 26 (1971), 223--236 (1972).
\bibitem{Shi62} T.~Shirota, \emph{On the propagation of regularity of solutions of partial differential equations with constant coefficients}, Proc. Japan Acad. 38 (1962), 587--590.
\bibitem{Tre66} F.~Tr\`eves, \emph{Linear partial differential equations with constant coefficients}, Gordon and Breach, New York, 1966.
\bibitem{Vog83} D.~Vogt, \emph{On the solvability of \(P(D)f=g\) for vector valued functions}, RIMS K\^oky\^uroku 508 (1983), 168--182.
\bibitem{Wak78} S.~Wakabayashi, \emph{Propagation of singularities for hyperbolic operators with constant coefficient principal part}, Tsukuba J. Math. 2 (1978), 91--107.
\bibitem{Wak83} S.~Wakabayashi, \emph{Singularities of solutions of the Cauchy problems for operators with nearly constant coefficient hyperbolic principal part}, Comm. Partial Differential Equations 8 (1983), 347--406.
\bibitem{Wak85} S.~Wakabayashi, \emph{Singularities of solutions of the Cauchy problem for hyperbolic systems in Gevrey classes}, Japan. J. Math. (N.S.) 11 (1985), 157--201.
\bibitem{Wak14} S.~Wakabayashi, \emph{Singularities of solutions to the Cauchy problem for a class of second-order hyperbolic operators}, Funkcial. Ekvac. 57 (2014), 375--448.
\bibitem{Yam75} H.~Yamada, \emph{Minimal singular sets for linear differential operators with constant coefficients}, Funkcial. Ekvac. 18 (1975), 245--255.
\end{thebibliography}
\end{document}